\documentclass[11pt]{amsart}
\usepackage[a4paper,hmargin=22mm,vmargin=21mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Uniform linearity for graph and mixed 3-manifold groups},pdfauthor={Chunxin Yan}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ad}{Ad}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\orb}{\mathrm{orb}}
\newcommand{\parab}{\mathrm{par}}
\newcommand{\om}{\omega}
\newcommand{\Pa}{\mathcal P}
\newcommand{\head}[1]{\par\smallskip\noindent\emph{#1.}\enspace}

\DeclareMathOperator{\PGL}{PGL}
\newcommand{\U}{\mathcal U}
\title[Uniform linearity for graph and mixed manifolds]{Uniform linearity for graph and mixed $3$-manifold groups}
\author{Chunxin Yan}
\address{Huainan Normal University, Huainan, Anhui, China}
\date{}

\begin{document}
\begin{abstract}
We prove that the fundamental group of every compact connected orientable irreducible $3$-manifold with empty or toroidal boundary embeds in $\mathrm{GL}_{5\,184}(\mathbb R)$. The bound improves to $272$ for graph manifolds and to $240$ when all JSJ pieces are hyperbolic. In particular, the bound for mixed manifolds is independent of the number of pieces and the gluing maps.
\end{abstract}
\maketitle

\section{Introduction}
The fundamental group of a complete hyperbolic $3$-manifold acts faithfully on $\R^4$ via the hyperboloid model of $\mathbb H^3$. Thurston asked whether every finitely generated $3$-manifold group embeds in $\GL_4(\R)$ \cite[Problem~3.33(A)]{Kirby}. Button \cite{Button} gave a negative answer. He constructed closed orientable graph manifolds whose fundamental groups do not embed in $\GL_4(k)$ over any field $k$.

If the dimension is allowed to depend on the manifold, every compact $3$-manifold group admits a faithful real representation. Przytycki and Wise \cite[Theorem~1.1 and Corollary~1.2]{PW} established linearity for mixed manifolds. Wise \cite{Wise} and, independently, Wu and Ye \cite{WY} settled the remaining case of closed graph manifolds.

Can one choose the same dimension for all compact $3$-manifolds? Aschenbrenner, Friedl and Wilton asked this question in \cite[Question~7.3.1(2)]{AFW}. See also \cite[Problem~3.37(b)]{K3}. The general proofs of linearity give no such bound. For example, inducing a representation from a finite cover multiplies its dimension by the degree of the cover, which can be difficult to control \cite[Remark~0.3]{WY}.

We answer this question for compact connected orientable irreducible $3$-manifolds with empty or toroidal boundary. We prove that $5\,184$ dimensions suffice for every manifold in this class, regardless of the number of JSJ pieces or the maps used to glue them.

Unless otherwise stated, $M$ denotes a manifold in this class. We call $M$ a \emph{graph manifold} if it can be cut along incompressible tori into Seifert fibered spaces. We call it \emph{mixed} if its JSJ decomposition contains both hyperbolic and Seifert pieces.

Guo \cite[Theorem~1]{Guo} proved that dimension ten suffices for Seifert fibered spaces. The preprint \cite[Theorem~A]{Uniform}, contributed by Wenbiao Liu, gives a bound of $1\,372$ for graph manifolds. Our first theorem reduces this bound to $272$ and shows how to recover the fiber slopes from the representation.

For a graph manifold, choose a minimal number of tori cutting $M$ into Seifert pieces and fix a fibration on each piece. Denote these tori by $\mathcal T$. Otherwise let $\mathcal T$ be the JSJ tori. Let $\mathcal B$ consist of the tori in $\mathcal T$ and the boundary components of $M$. For $T\in\mathcal B$, let $P_T$ be the image of $\pi_1(T)$ in $\pi_1(M)$, defined up to conjugacy. A slope on $T$ is a line in $\pi_1(T)\otimes_\Z\mathbb Q$.

\begin{thm}\label{main}
If $M$ is a graph manifold, there is a faithful representation $\rho:\pi_1(M)\to\GL_{272}(\R)$ with the following properties.
\begin{enumerate}
\item[(i)] If $\mathcal B\ne\varnothing$, then $\rho(g)$ is unipotent if and only if $g$ is conjugate into $P_T$ for some $T\in\mathcal B$.
\item[(ii)] Suppose $T\in\mathcal T$ and the base orbifolds on both sides of $T$ have negative Euler characteristic. For $1\ne h\in\pi_1(T)$, the largest Jordan block of $\rho(h)$ has size
\[
 \begin{cases}
 8&\text{if $h$ lies on either fiber slope},\\
 15&\text{otherwise}.
 \end{cases}
\]
\end{enumerate}
\end{thm}

Part~\textup{(ii)} also applies when the two sides of $T$ belong to the same piece. The dimension is independent of the intersection numbers of the fiber slopes.

In a mixed manifold, a single hyperbolic piece may meet both Seifert pieces and other hyperbolic pieces. We need one representation of its fundamental group that is compatible with all its neighbors.

\begin{thm}\label{mixed}
If $M$ is mixed, there is a faithful representation
\[
 \rho:\pi_1(M)\longrightarrow\GL_{5\,184}(\R)
\]
such that $\rho(g)$ is unipotent if and only if $g$ is conjugate into $P_T$ for some $T\in\mathcal B$.
\end{thm}

Even when all pieces are hyperbolic, their holonomy representations need not agree on a common torus. In this case we can solve the matching problem in a smaller dimension.

\begin{thm}\label{mallhyper}
If all pieces are hyperbolic, there is a faithful representation of $\pi_1(M)$ in $\GL_{240}(\R)$. When $\mathcal B\ne\varnothing$, the representation can be chosen to satisfy Theorem~\ref{main}\textup{(i)}.
\end{thm}

Theorem~\ref{main} also gives a bound for nonorientable manifolds by passing to the orientation double cover.

\begin{cor}\label{nonor}
If the orientation double cover of a connected nonorientable $3$-manifold $M$ is a graph manifold, then $\pi_1(M)$ embeds in $\GL_{544}(\R)$.
\end{cor}
\begin{proof}
Induce the representation of the index-two subgroup given by Theorem~\ref{main}. The subgroup acts faithfully on one summand, and every element outside it interchanges the two summands.
\end{proof}

\subsection*{Gluing the pieces}
Suppose that we glue two Seifert pieces along a torus. Each piece has a faithful representation of small dimension. To glue the representations, a single change of basis must identify the actions of both generators of the torus group. Even then, a nontrivial loop crossing the torus several times may lie in the kernel.

Each side of the torus singles out a slope, represented by a regular fiber. The two slopes may have arbitrarily large intersection number. The construction in \cite{Uniform} uses a relative cup product to prescribe the fiber action and finite-order characters to match the boundary actions. We choose a unipotent action in which a change of basis interchanges the matrices of the two fibers. This symmetry lets us match the actions for every choice of the two distinct slopes.

A hyperbolic piece presents a different difficulty. Its complete metric determines a Euclidean structure on each cusp torus up to similarity, and the gluing maps need not respect these structures. We use the deformation theory of Menal-Ferrer and Porti \cite{MFP,MFPtw} to vary the boundary actions simultaneously. This allows us to match two hyperbolic cusps and to prescribe the action of a neighboring Seifert fiber.

It remains to show that gluing introduces no kernel. Following the combination arguments in \cite{Wise,WY,Uniform}, we choose the changes of basis so that the resulting matrices record the length of a reduced path before specialization. Theorems~\ref{tree} and~\ref{mixedtree} give the precise statement.

Section~\ref{common} fixes notation for the torus actions used throughout the paper. Sections~\ref{model}--\ref{reduction} treat graph manifolds. Sections~\ref{mjets} and~\ref{mhhmatch} develop the construction for hyperbolic pieces. Sections~\ref{mnotation}--\ref{mcover} combine the two constructions and prove Theorems~\ref{mixed} and~\ref{mallhyper}.

\section{Preliminaries}\label{common}

We use two elementary facts about torus actions. The first allows us to compare two actions on a finite-index subgroup. The second describes the action of one generator on the Jordan blocks of the other.

\subsection{Unipotent representations of a torus group}
Let $P\cong\Z^2$ and let $\tau:P\to\GL(E)$ be a unipotent representation over $k=\R$ or $\C$. For $h\in P$ put $N_h=\log\tau(h)$. The logarithm and exponential are inverse finite sums on unipotent and nilpotent matrices, respectively. Since the matrices commute,
\[
 N_{hh'}=N_h+N_{h'},\qquad N_{h^d}=dN_h.
\]
Thus $h\mapsto N_h$ extends uniquely to a $\mathbb Q$-linear map on $P\otimes_\Z\mathbb Q$. If $z,z'$ represent distinct slopes, they form a basis of this vector space. A change of basis that identifies two unipotent actions on $z$ and $z'$ therefore identifies them on all of $P$.

\subsection{Jordan blocks and multiplicity spaces}
For a nilpotent operator $T$ on $E$, let $x$ act by $T$. A Jordan decomposition then has the form
\[
 E=\bigoplus_{l\ge1} k[x]/(x^l)\otimes_k V_l .
\]
We call the summand of length $l$ \emph{row $l$}. Its multiplicity space $V_l$ has dimension equal to the number of blocks of length $l$. The same block lengths occur for $\exp T$, since $\exp T-I$ is $T$ times an invertible polynomial in $T$.

Give $x^a\otimes V_l$ degree $2a-l+1$. A map from row $l$ to row $m$ commuting with $T$ is a sum of maps
\[
 1\otimes v\longmapsto x^j\otimes A v,\qquad
 A:V_l\to V_m,\qquad \max(0,m-l)\le j<m.
\]
Indeed, the image of $1\otimes v$ must be killed by $x^l$. Such a term has degree $2j+l-m\ge |l-m|$. In particular, a second logarithm commuting with $T$ has no terms of negative degree. Its degree-zero part acts on each row through an endomorphism of $V_l$.

\section{A representation of the torus group}\label{model}

We construct a faithful unipotent action of $P\cong\Z^2$ in which an involution exchanges two prescribed elements $z,z'$ of distinct slopes. For $h\in P$ write $h=a z+b z'$ in $P\otimes_\Z\mathbb Q$.

\subsection{The two logarithms}
For positive integers $l,m$ put $B_{lm}=\R[t,s]/(t^l,s^m)$. Define
\begin{equation}\label{rect}
 \begin{aligned}
 \mathcal I=\{&(1,1),(5,5),(8,8),(1,3),(3,1),(2,7),(7,2),\\
              &(4,8),(8,4),(6,7),(7,6)\},\qquad
 E_*=\bigoplus_{(l,m)\in\mathcal I} B_{lm}.
 \end{aligned}
\end{equation}
The dimension of $E_*$ is $1+25+64+2(3+14+32+42)=272$. Write $T_*,S_*$ for multiplication by $t,s$, respectively. The representation
\begin{equation}\label{torus}
 \tau_{z,z'}(h)=\exp(aT_*+bS_*)
\end{equation}
is faithful since $T_*,S_*$ are linearly independent commuting nilpotent operators and the logarithm recovers their linear combination.

\begin{lem}\label{slopes}
For $h\ne 1$ the nilpotency index of $\tau_{z,z'}(h)-I$ is $8$ if $ab=0$ and $15$ if $ab\ne0$.
\end{lem}
\begin{proof}
Set $N=aT_*+bS_*$. By Section~\ref{common}, $\exp N-I$ and $N$ have the same nilpotency index. Both $T_*$ and $S_*$ have index $8$. Each summand has top total degree at most $14$, so $N^{15}=0$. On $B_{88}$ we have
\[
 N^{14}(1)=\binom{14}{7}a^7 b^7 t^7s^7.
\]
This is nonzero whenever $ab\ne0$.
\end{proof}

\subsection{An involution exchanging the two slopes}
Let $\sigma$ be the involution that sends $f(t,s)\in B_{lm}$ to $f(s,t)\in B_{ml}$. We can vary this involution on the six-dimensional subspace $B_{13}\oplus B_{31}$ while keeping its action on the two logarithms. On this subspace put

\[
 N(f,g)=(f(0)s^2,-g(0)t^2),
\]
and set $N=0$ on the other summands. Then $N^2=0$, $\sigma N=-N\sigma$, and $T_*,S_*$ annihilate $N$ on both sides. For an indeterminate $u$ put
\begin{equation}\label{flip}
 F(u)=\sigma+uN .
\end{equation}
It follows that $F(u)^2=I$, $F(u)T_*=S_*F(u)$ and $F(u)S_*=T_*F(u)$. Section~\ref{gluing} uses the two-dimensional image of $N$ to measure the length of a path.

\section{The defining relation of the base group}\label{prelim}

\subsection{The two fiber slopes}
Let $N$ be a compact connected orientable Seifert fibered space with nonempty boundary. Its base $X$ has only cone points as singularities. Write $b$ for the number of boundary components and $q_1,\ldots,q_s$ for the cone orders. Throughout Sections~\ref{prelim}--\ref{gluing} we assume that
\[
 \chi_{\orb}(X)=\chi(|X|)-\sum_{a=1}^s(1-1/q_a)<0.
\]
The surface $|X|$ may be nonorientable. Write $H=\pi_1(N)$, $\Gamma=\pi_1^{\orb}(X)$ and let $\omega:\Gamma\to\{1,-1\}$ be the orientation character of $X$. The fibration gives the exact sequence \cite[Lemma~3.2]{Scott}
\begin{equation}\label{ses}
 1\longrightarrow\langle z\rangle\cong\Z\longrightarrow H
 \xrightarrow{\ \pi\ }\Gamma\longrightarrow1,\qquad
 hzh^{-1}=z^{\omega(\pi(h))}.
\end{equation}
Here $z$ is an oriented regular fiber. Since $N$ is orientable, a loop reverses the fiber orientation precisely when its projection reverses the orientation of the base.

Using the standard presentation below, choose a generator $\gamma_i$ of each boundary subgroup $\Gamma_i$ of $\Gamma$ and a lift $c_i$ on the corresponding torus. We use paths to a common basepoint throughout. The torus group is
\[
 P_i=\pi^{-1}(\Gamma_i)=\langle c_i,z\rangle\cong\Z^2 .
\]
If the fiber of an adjacent piece represents $c_i^{p_i}z^{q_i'}$, where $p_i\ne0$, the homomorphism $P_i\to\R$ that takes $z$ to $1$ and the other fiber to $0$ takes $c_i$ to $-q_i'/p_i$. Our aim is to realize any such choice of real numbers on all boundary tori at once.

\subsection{The base and its boundary subgroups}
The interior of $X$ has a complete finite-area hyperbolic structure with a cusp for each boundary component \cite[Theorem~6.2.12]{Martelli}. Its holonomy gives an embedding
\[
 j:\Gamma\hookrightarrow\operatorname{Isom}(\mathbb H^2)\cong\PGL_2(\R).
\]
Let $L_i\subset\R^2$ be the line representing the fixed point of $j(\gamma_i)$ on $\partial\mathbb H^2=\mathbb{RP}^1$. The lifts of disjoint cusp neighborhoods are disjoint horoballs. Two horoballs with the same center intersect, so the stabilizer of that center is the stabilizer of the chosen horoball, namely $\Gamma_i$. Distinct cusps give distinct orbits. Thus
\begin{equation}\label{cusp}
 j(g)L_k=L_i\quad\Longleftrightarrow\quad i=k\ \text{and}\ g\in\Gamma_i .
\end{equation}
In particular, distinct chosen boundary subgroups intersect trivially.

\subsection{Linearizing the relation}
Let $Q_i$ be the elliptic generator around cone point $i$. With the usual choices of paths and orientations the defining relations of $\Gamma$ are $Q_i^{q_i}=1$ and
\begin{equation}\label{baseword}
 \mathcal R=H_0 Q_1\cdots Q_s\gamma_1\cdots\gamma_b=1,\qquad
 H_0=\prod_{j=1}^g[a_j,b_j]\quad\text{or}\quad H_0=\prod_{j=1}^n a_j^2 .
\end{equation}
The two expressions for $H_0$ correspond to an orientable surface of genus $g$ and a nonorientable surface of genus $n$, respectively. Here $[a,b]=aba^{-1}b^{-1}$, and only the generators in the product of squares reverse orientation. Call the cone and boundary generators local and all others free.

Let $\mathbb F$ be $\R$ or $\C$. For a finite-dimensional $\Gamma$-module $M$ over $\mathbb F$, let $M(\omega)$ denote its twist by $\omega$. Write $H^1(\Gamma,M)$ for the space of maps satisfying $u(gh)=u(g)+g u(h)$, modulo $u(g)=(1-g)v$ with $v\in M$. Set
\[
 \Pa(M)=H^1_{\parab}(\Gamma,M)
 =\ker\Big(H^1(\Gamma,M)\longrightarrow\bigoplus_i H^1(\Gamma_i,M)\Big).
\]
Thus a representative of a class in $\Pa(M)$ satisfies $u(\gamma_i)\in(1-\gamma_i)M$. A local conjugacy class will mean the prescribed conjugacy class of a local generator.

Introduce a variable $X_g\in M$ for each generator. For free $g$ place $+X_g$ before $g$ and $-X_g$ after $g^{-1}$ in \eqref{baseword}. For local $g$ place $+X_g$ before and $-X_g$ after $g$. For example, a square gives two positive occurrences of $X_g$. For matrices these rules are the first variations of $g\mapsto\exp(X_g)g$ on free generators and $g\mapsto\exp(X_g)g\exp(-X_g)$ on local generators.

Number the occurrences from left to right. Let $\epsilon_j$ be the sign of occurrence $j$, let $g_j$ be its generator, and let $P_j$ be the product of the constant letters preceding it. Define
\[
 h_j=\epsilon_j P_j X_{g_j},\qquad \mathcal D_M X=\sum_j h_j.
\]
For $N=M^*(\omega)$ the evaluation pairing satisfies $\langle P u,P v\rangle=\omega(P)\langle u,v\rangle$ for $u\in M$, $v\in N$.

\begin{lem}\label{linear}
The annihilator in $M^*$ of $\operatorname{im}\mathcal D_M$ is the underlying space of $N^\Gamma$. After quotienting $\ker\mathcal D_M$ by infinitesimal simultaneous conjugations and by changes $X_g\mapsto X_g+w$ with $gw=w$ at local generators, we obtain $\Pa(M)$.
\end{lem}
\begin{proof}
For $v\in N$ the coefficient of a variable in $\langle\mathcal D_M X,v\rangle$ is the sum of $\epsilon_j\omega(P_j)P_j^{-1}v$ at its two occurrences. The signs $\epsilon_j\omega(P_j)$ are opposite in each pair. We call $P^{-1}v$ the state after a prefix $P$. If $v$ annihilates the image, the states $P_j^{-1}v$ at paired occurrences must coincide.

For a local generator this says that its constant fixes the incoming state. For a square the two states before the two copies agree, so its generator fixes the incoming state. For $aba^{-1}b^{-1}$ write $s_0,\ldots,s_4$ for the successive states before and after the four letters. Pairing gives $s_0=s_3$, $s_1=s_4$. Since $s_1=a^{-1}s_0$, $s_3=a s_2$, the first equality gives $s_1=s_2$. Now $s_2=b^{-1}s_1$ and $s_4=b s_3$ give $s_3=s_1$. Thus all five states agree. Reading the word proves invariance under every generator. The converse follows from the opposite signs.

For the kernel, set $u(g)=X_g$ on free generators and $u(g)=(1-g)X_g$ on local generators. The linear relation is exactly $u(\mathcal R)=0$. Cone power relations telescope, and every cocycle on a finite cyclic group is a coboundary by averaging. The ambiguity of $X_g$ on local generators is $\ker(1-g)$. By infinitesimal simultaneous conjugation we mean the change giving $u(g)=(1-g)v$, as required.
\end{proof}

\begin{cor}\label{cohom}
Writing $p(M)=\dim\Pa(M)$ and summing over local generators $x$, we have
\begin{equation}\label{dimension}
 p(M)=(s-\chi(|X|))\dim M-\sum_x\dim M^x+\dim M^\Gamma+
 \dim(M^*(\omega))^\Gamma .
\end{equation}
If $(M^*(\omega))^\Gamma=0$, then restriction $H^1(\Gamma,M)\to\bigoplus_i H^1(\Gamma_i,M)$ is onto.
\end{cor}
\begin{proof}
There are $2-b-\chi(|X|)$ free generators. Count their variables and the images $(1-x)M$ on the local generators. Subtract the rank in Lemma~\ref{linear} and the dimension $\dim M-\dim M^\Gamma$ of principal cocycles. This proves the formula. For surjectivity, prescribe representatives of the boundary classes and start with zero on the other generators. The error on $\mathcal R$ can be canceled by $\mathcal D_M$ without changing the boundary classes.
\end{proof}
For orientable $X$, \eqref{dimension} is Weil's formula \cite[pp.~154--156]{Weil}.

\subsection{The pairing from the quadratic term}
When the variables are matrices, moving the constants to the right in the perturbed relation gives the ordered product of $\exp(h_j)$, with conjugation as the action. The second-order term in its logarithm is $\frac12\sum_{i<j}[h_i,h_j]$, where now $[A,B]=AB-BA$. We need the following bilinear form associated to this term.

\begin{lem}\label{pair}
For $X\in\ker\mathcal D_M$, $Y\in\ker\mathcal D_N$ let $h_j,k_j$ be their respective lists. The form
\[
 B(X,Y)=\frac12\sum_{i<j}
  \big(\langle h_i,k_j\rangle-\langle h_j,k_i\rangle\big)
 =\sum_j\left\langle\sum_{i<j}h_i+\tfrac12 h_j,k_j\right\rangle
\]
induces a perfect pairing $\Pa(M)\times\Pa(N)\to\mathbb F$.
\end{lem}
\begin{proof}
The equality of the two expressions follows from $\sum h_j=\sum k_j=0$. Suppose $B(X,Y)=0$ on $\ker\mathcal D_N$. The annihilator of a kernel is the image of the transpose. Thus there is $v\in M$ such that after subtracting $v$ from each first argument in the last sum, the expression vanishes for \emph{all} $Y$.

Start with state $-v$. At each constant $g$ replace the state $s$ by $g^{-1}s$, and at occurrence $j$ of the variable for $g$ replace it by $s+\epsilon_j X_g$. Its value halfway through this addition is
$P_j^{-1}(\sum_{i<j}h_i+h_j/2-v)$.
The two midpoint states of each variable agree by the opposite signs in Lemma~\ref{linear}. Thus for a pair of opposite increments the state before the first equals the state after the second, and the other endpoints agree as well. For equal increments the two starting states agree and the two ending states agree.

On a local generator the state returns to its initial value $s$, and $g$ fixes $s+X_g$. On a square the map $f_g(s)=g^{-1}(s+X_g)$ fixes the incoming state. On a handle the four transitions are $f_a,f_b,f_a^{-1},f_b^{-1}$. The paired endpoints give $s_0=s_3$, $s_1=s_2$ for $a$ and $s_1=s_4$, $s_2=s_3$ for $b$. Thus each of the maps $f_a,f_b$ fixes the common state. Each complete factor in \eqref{baseword} therefore returns to the initial state $-v$. Consequently $u(g)=(1-g)v$ on every generator. Conversely these values, with the allowed fixed-vector ambiguities, give equal midpoints and hence zero pairing. Interchanging $M,N$ changes the sign of the form and gives the other radical.
\end{proof}

\subsection{Prescribing the fiber coordinate}
We first choose a real coordinate along the fiber without imposing boundary conditions. There is a map $\ell:H\to\R$ satisfying
\begin{equation}\label{coordinate}
 \ell(z)=1,\qquad
 \ell(hk)=\ell(h)+\omega(\pi(h))\ell(k).
\end{equation}

To see this, eliminate $\gamma_b$ using \eqref{baseword}. Lift the remaining generators to $H$. Apart from the fiber conjugation relations the only necessary relations are $\widehat Q_j^{q_j}=z^{m_j}$ for integers $m_j$. Indeed the resulting abstract group maps onto $H$ and induces an isomorphism after quotienting by the fiber. The map on the cyclic kernel is injective since $z$ has infinite order in $H$. Send $z$ to translation by one on $\R$, $\widehat Q_j$ to translation by $m_j/q_j$ and each other lift to multiplication by its orientation sign. The translation part of the resulting affine action gives $\ell$.

For chosen boundary values $r_i$ we shall correct $\ell(c_i)$ by $\nu_i=r_i-\ell(c_i)$. For example, in the product of a once-punctured torus with a circle, the boundary curve in the surface is a commutator. Every additive coordinate vanishes on it. The matrix construction in Section~\ref{lifting} allows any real value.

\section{Modules for the base group}\label{module}

For each length $l$ of the fiber action, we need a module $V_l$ on which a cusp generator has the block lengths $m$ prescribed by \eqref{rect}. We reserve $B_{13}$ for the matrix coefficient used in gluing. The other ten summands must also allow the changes of the boundary values described in Section~\ref{prelim}.

Write $\mathbf{1}$ for the trivial real line and $J_m$ for one unipotent block of length $m$. For odd $d$ let $A_d=\Sym^{d-1}(\R^2)$ with the action induced by $j$. Representatives of an element of $\PGL_2(\R)$ with absolute determinant one differ only by sign and so give the same even symmetric power. Put $C=A_3$ and $A=A_5$.

\begin{prop}\label{baseprop}
There exist real $\Gamma$-modules $V_1,\ldots,V_8$ as in the following table. The last row lists the Jordan block lengths for each boundary generator.
\begin{equation}\label{profile}
\begin{array}{c|cccccccc}
 l&1&2&3&4&5&6&7&8\\\hline
 V_l&\mathbf{1}&R&\mathbf{1}&P&A&D&Q&W\\
 \dim V_l&1&7&1&8&5&7&8&12\\
 m&1&7&1&8&5&7&2,6&4,8
\end{array}
\end{equation}
They satisfy the following conditions.
\begin{enumerate}

\item[(i)] All rows are absolutely irreducible with one exception. For $X=D^2(2,3)$, the disk with cone orders $2,3$, we take a nonsplit sequence
\[
 0\longrightarrow A\xrightarrow{\iota} Q\longrightarrow C\longrightarrow0 .
\]
Every row has scalar endomorphisms. Between distinct rows the only nonzero equivariant maps, up to scalars, are the identifications $V_1=V_3$ and, in this exceptional case, $\iota$. For $\omega\ne1$ all $\Hom_\Gamma(V_i,V_j(\omega))$ vanish.

\item[(ii)] For $1\le l\le7$, the space $H^1_{\parab}(\Gamma,\Hom(V_{l+1},V_l))$ is nonzero. It has dimension at least two for $l=1,2,6$.

\item[(iii)] In the exceptional case, postcomposition by $\iota$ induces an injection $\Pa(\Hom(D,A))\to\Pa(\Hom(D,Q))$.

\end{enumerate}
\end{prop}

We shall also use a separate summand $C$ on which the fiber acts trivially. It adds the pair $(1,3)$ to \eqref{profile}, completing the symmetry, and provides a matrix coefficient for the proof of faithfulness.

\subsection{Deformations with fixed local classes}
Put $\delta=1$ if $X$ is orientable and $\delta=0$ otherwise. For a representation $E$ of dimension $d$ with scalar endomorphisms and, if $\delta=0$, no maps to $E(\omega)$, the space of representations with its local classes is smooth near $E$ of dimension
\begin{equation}\label{ambient}
 d^2-1+p(\End E).
\end{equation}
Indeed take the word map on the product of the free generator groups and the local conjugacy classes. Its differential has image $\operatorname{im}\mathcal D_{\End E}$ after translation to the identity. Its cokernel has dimension $\delta$ by Lemma~\ref{linear} and the trace identification of $\End E$ with its dual. When $\delta=1$ the word has determinant one, so the differential is onto the tangent space of $\SL_d$. Otherwise it is onto the tangent space of $\GL_d$. The implicit function theorem and the kernel description in Lemma~\ref{linear} give \eqref{ambient}. The same reasoning applies with fixed determinants on the free generators, replacing $\End E$ by its trace-zero part provided the latter has no twisted invariants.

The modules $A_d$ remain absolutely irreducible on $\ker\omega$. Indeed the orientation-preserving subgroup of the uniformizing group is a non-elementary lattice, so its image is Zariski dense in $\PSL_2(\mathbb C)$. Every proper algebraic subgroup is finite or virtually solvable. Now use irreducibility of the symmetric powers of $\SL_2(\mathbb C)$. In particular, if $\omega$ is nontrivial then $A_d$ is not isomorphic to $A_d(\omega)$. An intertwiner restricts to a scalar on $\ker\omega$ and must anticommute with an invertible orientation-reversing action.

A boundary generator acts on $A_d$ by $J_d$, since the logarithm in suitable coordinates is a nonzero multiple of $x\partial_y$ on degree-$(d-1)$ polynomials. At a cone point of order $q$ the exponents of the eigenvalues, with respect to a primitive $q$th root of unity, are $-(d-1)/2,\ldots,(d-1)/2$.
For two modules $Y,Z$, the fixed dimension on $\Hom(Z,Y)$ is the sum of the products of multiplicities of equal residues at a cone point. At a cusp it is the sum of $\min(l,m)$ over pairs of blocks, one from each module.

The modules at lengths two and six usually have the same local data. We separate their global actions to limit the number of equivariant maps in Proposition~\ref{baseprop}(i). A third realization of the same data will be used as the quotient of the initial extension defining $W$.

\begin{lem}\label{deform}
There exist two real modules $D,B$ with the same conjugacy classes as $A_7$ on all cone and boundary generators. The three modules $A_7,D,B$ are pairwise inequivalent as $\Gamma$-modules and remain absolutely irreducible on $\ker\omega$. If $\omega$ is nontrivial none is equivalent to the twist of any of the three by $\omega$.
\end{lem}
\begin{proof}

Apply the preceding calculation to $A_7$ with fixed determinants. Its trace-zero endomorphism module $\mathfrak g$ has no invariants, even after twisting, by irreducibility on $\ker\omega$.

The dimension of $\mathfrak g$ is $48$. Each boundary generator fixes a six-dimensional subspace, and the fixed dimensions at cone points for orders $2,3,4,5,6,\ge7$ are $24,16,12,10,8,6$, respectively. Thus \eqref{dimension} gives at least $48-24-16-6=2$ on a disk with two cone points. On a disk with at least three cone points it gives at least $24s-54$, and when $\chi(|X|)\le0$ it gives at least $24s-42\chi(|X|)-12$ since $b\le2-\chi(|X|)$. The latter bound is positive because $s>0$ if $\chi(|X|)=0$.

Absolute irreducibility on $\ker\omega$ is open by compactness of the complex Grassmannians. If $\omega\ne1$, the vanishing of the twisted intertwining space for two nearby representations is open as well, by the rank condition on the intertwining equations at $(A_7,A_7)$. In this neighborhood every conjugacy orbit has dimension $48$, strictly smaller than the dimension of the local manifold. Each orbit has measure zero in the local manifold by Sard's theorem, so finitely many cannot cover an open subset. This gives the required modules $D$ and $B$.
\end{proof}

\subsection{The module at length two}
Normally we use $R=A_7$. For a disk with cone orders $2,3$ or $3,3$ one has $H^1_{\parab}(\Gamma,A_7)=0$ by \eqref{dimension}. We give a different seven-dimensional module in these two cases.

Let $J$ be the lower unipotent Jordan block of size seven with subdiagonal entries one. Put
\[
 X_0=\frac1{32}
 \begin{pmatrix}
 0&32&576&2048&3072&2560&1024\\
 0&-32&-256&-512&-512&-256&0\\
 0&32&192&352&320&128&0\\
 0&-32&-160&-256&-192&-64&0\\
 0&32&128&160&96&32&0\\
 0&-32&-96&-96&-64&-32&0\\
 1&31&76&90&92&48&0
 \end{pmatrix}.
\]
For the disk with orders $2,3$, send the standard generators to $X_0$ and $Y_0=X_0J$, respectively. Direct multiplication gives $X_0^2=Y_0^3=I$ and $X_0Y_0=J$. For orders $3,3$ send the two generators to $X_0Y_0X_0$ and $Y_0$. Both have order three and their product is $J^2$. In either case the boundary generator is conjugate to the product or its inverse, so acts by a single block. A nonzero invariant complex subspace contains the last coordinate vector, since it is invariant under $J$ or $J^2$. Its image under $Y_0$ is $32$ times the first vector, which is cyclic for both $J$ and $J^2$. Thus $R$ is absolutely irreducible. The traces of $X_0$ and $Y_0$ are $-1,-2$. In particular $R$ is inequivalent to $D,B$, which have trace one at an order-three generator.

\subsection{Starting representations and deformations}
A construction with prescribed unipotent blocks also appears in \cite[Section~6.1]{Uniform}. We first construct three reducible representations. We then vary them while fixing every local conjugacy class.

We recall explicitly how to specify an extension of a module $D_2$ by $D_1$. With a vector space splitting, its matrices have the form
\[
 \begin{pmatrix}
 D_1(g)&u(g)D_2(g)\\0&D_2(g)
 \end{pmatrix}.
\]
Multiplication gives the cocycle identity for $u$ in $\Hom(D_2,D_1)$. Changing the splitting changes $u$ by a coboundary. Thus the extension is specified, up to equivalence, by $[u]\in H^1(\Gamma,\Hom(D_2,D_1))$.

At a boundary generator write $t=\gamma_i-1$. A block $J_m$ is the cyclic module $\R[t]/(t^m)$. In an extension of $J_n$ by $J_m$, choose a generator $u$ of the submodule and a lift $v$ of the quotient generator. The relations are
\[
 t^m u=0,\qquad t^n v=f(t)u.
\]
Changing $v$ changes $f$ by a multiple of $t^n$ modulo $t^m$. Hence the local extension space is $\R[t]/(t^{\min(m,n)})$ in these coordinates. If $f$ has order $k$ with $0<k<\min(m,n)$, the two block sizes are $k$ and $m+n-k$. Indeed, the first invariant factor of the relation matrix is the greatest common divisor $t^k$ of its entries and the determinant is $t^{m+n}$.
For $f$ of order zero the extension is cyclic, with a single block $J_{m+n}$.

Choose the following extensions. The final column specifies the local class at every cusp, using the same generators for repeated modules.
\[
 \begin{array}{c|c|c}
 &\text{exact sequence}& f(t)\\\hline
 P_0&0\to A\to P_0\to C\to0&1\\
 Q_0&0\to A\to Q_0\to C\to0&t^2\\
 W_0&0\to A\to W_0\to B\to0&t^4
 \end{array}
\]
Corollary~\ref{cohom} gives simultaneous lifts of these local classes, since neither $C(\omega)$ nor $B(\omega)$ admits a nonzero map from $A$. The block lengths are $8$ for $P_0$, $2,6$ for $Q_0$ and $4,8$ for $W_0$. All three extensions are nonsplit.

For a starting module $E$ write $L$ for the quotient by $A$, $k$ for the order of the local parameter and $m=\min(5,\dim L)$. The only proper nonzero complex submodule is $A_\C$, since any other would give a splitting after complexification, contrary to the local classes. An endomorphism acts by scalars on the two factors. These agree by nonsplitting, and $\Hom_\Gamma(L,A)=0$, so it is scalar. When $\omega\ne1$ the simple factors exclude maps to $E(\omega)$.

\subsection{Leaving the reducible locus}

Write $a=5$, $d=\dim L$, $n=a+d$ and $h=p(\Hom(L,A))$. At a cone the extension splits and the two off-diagonal fixed dimensions are equal. At a cusp the centralizer dimension is $n+2k$ by the two block sizes. The sum of the centralizer dimensions of $A,L$ there is $n$ and each off-diagonal fixed dimension is $m$. Substitution in \eqref{dimension} gives
\begin{equation}\label{gap}
 p(\End E)=p(\End A)+p(\End L)+2h+2b(m-k)-(1+\delta).
\end{equation}

We bound the dimension of the reducible locus near this starting point. Any nearby complex invariant proper nonzero subspace must have dimension $a$ and be close to $A_\C$ by compactness of the Grassmannians. There is at most one such space after shrinking the neighborhood. Indeed the induced submodule and quotient stay simple by openness, and a second space would map isomorphically to the quotient, impossible since $a\ne d$. Thus for a real point the space is real by conjugation. The local cone classes of the two factors stay fixed by discreteness of multiplicities. Their cusp matrices remain single unipotent blocks by openness of maximal nilpotency index within the unipotent locus.

Choosing the invariant plane requires $ad$ parameters. In local frames the two diagonal representations contribute
\[
 a^2-1+p(\End A)+d^2-1+p(\End L).
\]
For fixed diagonal representations, principal upper blocks have dimension $ad$ since $\Hom_\Gamma(L,A)=0$. The kernel of restriction on extension classes has dimension $h$, constant here by \eqref{dimension}. At each cusp a parameter of order exactly $k$ has dimension $m-k$. Hence the upper blocks contribute at most $ad+h+b(m-k)$. The resulting upper bound for the reducible locus is
\[
 n^2-2+p(\End A)+p(\End L)+h+b(m-k).
\]
These are dimensions of real semialgebraic sets. The bound follows by projecting the incidence set of representations and invariant planes, using the stated fiber bounds. Equivalently one can use local cyclic bases and constant-rank linear equations for the upper blocks.

Subtracting from \eqref{ambient} and using \eqref{gap}, the codimension is at least
\begin{equation}\label{codim}
 \boxed{h+b(m-k)-\delta.}
\end{equation}
When positive this gives nearby absolutely irreducible real points with all the same local classes.

\head{Checking the bound}
For the deformation of $P_0$ the bound is positive since $m-k=3$. For $Q_0,W_0$ it suffices to check $h$ for orientable bases with $b=1$. For $(A,C)$ the dimension of $\Hom(C,A)$ is 15, the cusp fixed dimension is 3 and the cone fixed dimensions for orders $2,3,\ge4$ are $7,5,3$. For $(A,B)$ the corresponding numbers are $35,5$ and $17,11,9,7,5,5$ for orders $2,3,4,5,6,\ge7$. These numbers follow by counting equal residues in the weight intervals. In genus at least one the bounds are $15-3$ and $35-5$ or larger. For a disk with $s\ge3$ the bounds are $8s-18$ and $18s-40$. With two cones, the pair $(2,2)$ is excluded. Thus $h\ge2$ for $(A,B)$, while for $(A,C)$ it is zero at $(2,3)$ and positive otherwise.

\begin{proof}[Proof of Proposition~\ref{baseprop}]
Use the deformations just obtained for $P,W$ and, except over $D^2(2,3)$, also for $Q$. Over this disk take $Q=Q_0$. The only equal dimensions to check among the nontrivial rows are $R,D$ and $P,Q$. The former pair was separated above, and the latter pair has different cusp partitions. The only simple submodule of $Q_0$ is $A$, and its only simple quotient is $C$, which does not occur as a row. This proves (i), including the twisted vanishings since they hold at the starting points and are open. For (iii), if a cocycle becomes principal after composition with $\iota$, the map $D\to Q$ defining that principal cocycle projects to an equivariant map $D\to C$. This projection vanishes. The original cocycle was therefore principal in $\Hom(D,A)$.

To check (ii), the following table gives the dimension $n$ of $\Hom(V_{l+1},V_l)$, its fixed dimensions at the cone points, and its fixed dimension $c$ at a cusp. At orders two and three in the first row we initially use $R=A_7$. The entries follow by the residue and block counts above, since the starting extensions split over finite cyclic groups and we kept the local classes fixed.
\begin{equation}\label{localcounts}
\begin{array}{c|r|rrrrrr|r}
 l& n&q=2&3&4&5&6&\ge7&c\\\hline
 1,2&7&3&3&1&1&1&1&1\\
 3&8&4&2&2&2&2&2&1\\
 4&40&20&14&10&8&8&8&5\\
 5&35&17&11&9&7&5&5&5\\
 6&56&28&18&14&10&8&8&8\\
 7&96&48&32&24&18&16&16&14
\end{array}
\end{equation}
Write $h$ for the entry in the column for $q=2$. If $X$ is a disk with $s\ge3$, the lower bound in \eqref{dimension} is at least $s(n-h)-n-c$. If $\chi(|X|)\le0$, it is at least $s(n-h)-\chi(|X|)(n-c)-2c$. The minima to check are $2n-3h-c$ for the disk, $n-h-2c$ for $\chi(|X|)=0$ (where $s\ge1$), and $n-3c$ for $\chi(|X|)<0$. Each is at least two in every row. For a disk with two cone points, rows $3$ through $7$ give lower bounds $1,1,2,2,2$ using the columns for $2,3$, since the two orders cannot both be two. In the first row at least one cone order is at least four unless we are in the two exceptional cases. This gives at least $7-3-1-1=2$. In the exceptional cases the order-three fixed dimension for $R$ is one by the trace of $Y_0$. The bounds are $7-3-1-1=2$ and $7-1-1-1=4$, respectively.
\end{proof}

\begin{rem}\label{forced}
The exception is forced by the prescribed block lengths and the scalar endomorphism condition.

Let $X=D^2(2,3)$ and let $Q$ be any eight-dimensional real module with cusp blocks $(2,6)$ and scalar endomorphisms. Let $u,v$ be the centralizer dimensions at the two cones. The cusp centralizer has dimension $12$. Applying \eqref{dimension} to $\End Q$ gives
\[
 0\le64-u-v-12+2.
\]
Since $u\ge32$ and $v\ge22$ by the sum of squared multiplicities, equality holds. Thus the multiplicities are $(4,4)$ and $(2,3,3)$, with the latter ordered by $1,\zeta_3,\bar\zeta_3$.

Apply \eqref{dimension} to $\Hom(C,Q)$ and $\Hom(A,Q)$. Before adding the two invariant terms, the answers are respectively
\[
 24-12-8-5=-1,\qquad 40-20-14-7=-1.
\]
Hence there is a nonzero map between $Q$ and each of $C,A$ in at least one direction. This rules out absolute irreducibility. Two injections would split $Q$ as $A\oplus C$, and two surjections would do the same by duality. Such a sum has cusp type $(5,3)$. Thus there is an injection and a surjection in opposite directions relative to $Q$. Their composite is zero by inequivalence of $A,C$, and the dimensions give exactness.
\end{rem}

\section{Prescribing the peripheral actions}\label{lifting}

Let $K_l=\R[t]/(t^l)$ with generator $1$, and write $D_l$ for the action on $V_l$. We use the rows of Section~\ref{common} and work on
\begin{equation}\label{space}
 E=C\oplus E',\qquad E'=\bigoplus_{l=1}^8 K_l\otimes V_l,\qquad
 \dim E=3+1+14+3+32+25+42+56+96=272 .
\end{equation}
Let $T$ be multiplication by $t$ on $E'$ and zero on $C$. Give $C$ degree zero and $t^a\otimes V_l$ degree $2a-l+1$. On $C$ let $D_0$ be the given action, and on $E'$ put
\[
 D_0(g)(t^a\otimes v)=\omega(g)^a t^a\otimes D_l(g)v\qquad(v\in V_l).
\]
Then $D_0(g)TD_0(g)^{-1}=\omega(g)T$. A map raises degree if it sends each homogeneous vector to a sum of terms of strictly larger degree.

\begin{prop}\label{prescribe}
For any $r_1,\ldots,r_b\in\R$, there is a faithful representation $\rho:H\to\GL(E)$ preserving the splitting $C\oplus E'$ with $\rho(z)=\exp T$. For every $h\in H$, the difference $\rho(h)-D_0(\pi(h))$ raises degree. For each boundary component there is an invertible $U_i$ commuting with $T$, equal to the identity on $C$, with $U_i-I$ raising degree, such that
\begin{equation}\label{peripheral}
 \rho(c_i^a z^d)=U_i\bigl(\exp((a r_i+d)T)\,D_0(\gamma_i)^a\bigr)U_i^{-1}
 \qquad(a,d\in\Z).
\end{equation}
\end{prop}

\subsection{The matrix equation}
We solve the relation \eqref{baseword} inside the centralizer of $T$. The case of scalar fiber translations illustrates the method. In Section~\ref{mlift} the boundary corrections can also mix the rows.

All corrections act on $E'$ and are extended by zero on $C$. Let $L_k$ consist of the homogeneous maps of degree $k$ on $E'$ commuting with $T$, with the conjugation action of $D_0$. Put
\[
 L_+=\bigoplus_{k=1}^{14}L_k,\qquad \U=I+L_+ .
\]
There are no higher degrees since the degrees on $E'$ range from $-7$ to $7$. Multiplication adds degrees, and exponential and logarithm are inverse polynomial maps between $L_+$ and $\U$.

\begin{proof}[Proof of Proposition~\ref{prescribe}]
Set $\nu_i=r_i-\ell(c_i)$. Take one variable $X_g\in L_+$ per generator and define $F$ on the generators of $\Gamma$ by
\[
\begin{array}{ll}
 \exp(X_g)D_0(g) & \text{on a free generator},\\
 \exp(X_g)D_0(g)\exp(-X_g)& \text{on a cone generator},\\
 \exp(X_g)\exp(\nu_i T)D_0(g)\exp(-X_g)&\text{on }g=\gamma_i .
\end{array}
\]
The cone orders are preserved. Moving all the constant matrices to the right, the product in \eqref{baseword} becomes
\begin{equation}\label{word}
 \exp(h_1)\cdots\exp(h_m)\exp(-\lambda T),\qquad
 \lambda=-\sum_i\nu_i,\qquad h_j=\epsilon_j\Ad(D_0(P_j))X_{g_j}.
\end{equation}
Indeed the prefixes at boundary letters preserve orientation, and $T$ commutes with every variable. If $\lambda=0$ take all variables zero. Otherwise we make the logarithm of \eqref{word} vanish in increasing degree. Write $X_k$ for the tuple of degree-$k$ parts of the variables, indexed by generators.

Write $[i,j;r]$ for the map $K_i\to K_j$ sending $1$ to $t^r$. The allowable positions, degrees and coefficient modules are
\begin{equation}\label{pos}
 \max(0,j-i)\le r<j,\qquad k=i-j+2r,\qquad
 M_{ijr}=\Hom(V_i,V_j)(\om^r).
\end{equation}
The first two formulas follow from Section~\ref{common}. The twist comes from the factor $\omega(g)^r$ on $t^r$. Composition adds the exponents unless the product vanishes.

Let $E_k$ denote the degree-$k$ term of the logarithm of \eqref{word}. Adding degree-$k$ variables changes $E_k$ by $\mathcal D_{L_k}X_k$. By Lemma~\ref{linear} the tests for solvability on a position are precisely
$f\mapsto\tr(Sf)$ with $S\in\Hom_\Gamma(V_j,V_i(\om^{r+1}))$. By Proposition~\ref{baseprop}, the full list for $k>0$ is
\[
\begin{array}{c|c|c}
 i\to j&r& S\\\hline
 i\to i&1,\ldots,i-1&I\\
 1\to3,\ 3\to1&2,\ 0\text{ respectively}&I\\

 7\to5\ \text{over }D^2(2,3)&0,\ldots,4&\iota
\end{array}
\]
When $\omega\ne1$ only odd $r$ survive. Thus there is no degree-one test.

\head{The quadratic term}
The linear and quadratic terms in the logarithm of the product of the variable exponentials are
\[
 \sum_j h_j+\tfrac12\sum_{a<b}[h_a,h_b].
\]
This follows by multiplying the quadratic Taylor polynomials and subtracting half the square of the linear term. In a tested position consider a composable pair of blocks, with the left factor from a list $X$ and the right factor from a list $Y$. The contribution of this ordered path is
\[
 \tfrac12\sum_{a<b}\tr\big(S(h_a^X h_b^Y-h_b^X h_a^Y)\big).
\]
This is precisely Lemma~\ref{pair} applied using $\langle f,g\rangle=\tr(Sfg)$. When $S$ is an inclusion we first postcompose the left factor by $S$. The twist in \eqref{pos} gives the sign $\om$ on this scalar pairing at every surviving test. Reverse paths on two diagonal rows have opposite traces by cyclicity.

\head{Degrees one and two}
For $1\le l\le7$ use degree-one positions
\[
 p_l=[l,l+1;1],\quad q_l=[l+1,l;0],
 \qquad X_1=\sum_l(p_l\otimes u_l+q_l\otimes v_l).
\]
Here $d_j=\dim V_j$ and $u_l,v_l$ are kernel representatives for the spaces $\Pa(\Hom(V_l,V_{l+1})(\om))$ and $\Pa(\Hom(V_{l+1},V_l))$. We use the same symbols for their classes. The two compositions between these rows are multiplication by $t$ on the respective rows. Choose
\[
 B(u_l,v_l)=\mu_l=\lambda\sum_{j=l+1}^8 d_j,\qquad \mu_8=0.
\]
All seven prescribed values are nonzero and can be realized by Proposition~\ref{baseprop}(ii) and Lemma~\ref{pair}. The degree-two diagonal test for row $i\ge2$ gives
$\mu_{i-1}-\mu_i-\lambda d_i=0$. Row one has no test since $tK_1=0$.

For $\omega=1$ we also impose the following conditions.

\begin{enumerate}
\item Choose $u_1,v_2$ independent in $\Pa(V_2)$. Choose $v_1,u_2$ in the dual space so that $B(u_1,v_1)=\mu_1$, $B(u_2,v_2)=\mu_2$ and $B(u_2,u_1)=B(v_1,v_2)=0$. These last two equations eliminate $1\to3$ and $3\to1$.
\item For $X=D^2(2,3)$ choose $u_6\in\Pa(\Hom(D,V_7))$ independent of $\iota v_5$. The latter is nonzero by injectivity and $\mu_5\ne0$. The space has dimension at least two by duality and Proposition~\ref{baseprop}(ii). Choose $v_6$ with $B(u_6,v_6)=\mu_6$ and $B(\iota v_5,v_6)=0$. The second condition eliminates $7\to5$.
\end{enumerate}
Lemma~\ref{linear} now supplies $X_2$.

\head{Degrees three through fourteen}
Suppose all lower terms vanish. Change $X_{k-1}$ by a kernel element $\Delta$. This keeps degree $k-1$ fixed. Since $2(k-1)>k$ and $(k-1)+2>k$, only the quadratic term involving $\Delta$ and $X_1$ changes degree $k$. Thus the same formula $B$ computes the change, without any hypothesis on the previous higher terms.

For $k=2h$ with diagonal tests, use on row $i\ge h+1$ a multiple of
\[
 [i,i-1;h-1]\otimes v_{i-1}.
\]
The exponent is allowed since $h-1\le i-2$. Its twist is trivial since $h$ must be odd when $\om\ne1$. The change per unit coefficient on row $i$ is $\mu_{i-1}$, and on row $i-1$ it is $-\mu_{i-1}$ if the latter test exists. There is no other diagonal change. Descend from row 8 to row $h+1$. This kills every diagonal test. We allow the $7\to5$ test to change at this stage.

There is only one further type of test, over $D^2(2,3)$. For $[7,5;r]$ with $k=2+2r>2$, change $X_{k-1}$ by
\[
 [7,6;r]\otimes w,\qquad w\in\Pa(\Hom(Q,D)).
\]
Here $1\le r\le4$, and we use a kernel representative of $w$. Composition on the left with $q_5$ gives $[7,5;r]$, so the test changes by $B(\iota v_5,w)$. The other possible paths are $8\to6$ and the returns on rows six and seven. Only the returns are tested. They have values $\pm B(u_6,w)$ when the corresponding powers of $t$ survive. By independence of $u_6,\iota v_5$ we can impose $B(u_6,w)=0$ while assigning $B(\iota v_5,w)$ arbitrarily.

With the updated error $E_k$ and the variables of degree $k$ initially zero, solve $\mathcal D_{L_k}X_k=-E_k$ by Lemma~\ref{linear}. After degree fourteen the relation holds exactly. Thus $F$ extends to a representation of $\Gamma$ on $E$ and $F(g)D_0(g)^{-1}\in\U$, since $D_0$ normalizes $\U$. Put
\[
 \rho(h)=\exp(\ell(h)T)F(\pi(h)).
\]
The sign rule $F(g)TF(g)^{-1}=\omega(g)T$ and \eqref{coordinate} give multiplicativity. Taking $U_i=\exp(X_{\gamma_i})$ gives \eqref{peripheral}, since $\ell(c_i)+\nu_i=r_i$.

The resulting representation restricts on $C$ to the symmetric square of the base holonomy composed with $\pi$. This representation of $\Gamma$ is faithful, since fixing every pure square forces a projective transformation to fix every line. Hence $\ker\rho\subseteq\langle z\rangle$. On the latter subgroup $\rho(z^m)=\exp(mT)$ is the identity only for $m=0$. This proves the proposition.
\end{proof}

\section{Gluing along tori}\label{gluing}

We first state the gluing result in a form that includes the orientable twisted interval bundle $K$ over the Klein bottle. Its boundary is a single torus. Write
\begin{equation}\label{Klein}
 \pi_1(K)=\langle a,b\mid aba^{-1}=b^{-1}\rangle,\qquad
 P=\pi_1(\partial K)=\langle a^2,b\rangle .
\end{equation}
Conjugation by $a$ induces the involution $\mu=\operatorname{diag}(1,-1)$ on $P$ in this basis.

\begin{prop}\label{glue}
Let $M$ be connected and obtained from finitely many compact orientable Seifert pieces with nonempty boundary by identifying pairs of boundary tori. Suppose at least one piece has base of negative orbifold Euler characteristic, and every other piece either has such a base or is a copy of $K$. Assume the following conditions.
\begin{enumerate}
\item[(i)] On a torus between two pieces with negative base Euler characteristic the two fiber slopes are distinct.
\item[(ii)] On a torus adjoining $K$ the fiber slope from the other piece is not fixed by $\mu$.
\end{enumerate}
Then $\pi_1(M)$ admits a faithful representation in $\GL_{272}(\R)$ in which an element acts unipotently if and only if it is conjugate into a boundary or gluing torus group. On a torus as in \textup{(i)} the restriction is conjugate to \eqref{torus} for the two fiber slopes.

\end{prop}

Call a vertex with negative base Euler characteristic a principal vertex. Give each edge between principal vertices length one and each edge to a terminal $K$ length $1/2$. Let $\mathfrak T$ be the Bass--Serre tree of this splitting. We prove the following more precise assertion as part of the construction.

\begin{thm}\label{tree}
Under the hypotheses of Proposition~\ref{glue}, for any principal base vertex $o$ of $\mathfrak T$, there are a countable field $k\subset\R$ and a representation $\rho_u$ over $k[u]$ in dimension $272$ such that
\begin{equation}\label{distance}
 \log_{|\varpi|^{-1}}\|\rho_u(g)\|=d_{\mathfrak T}(o,go),\qquad u=\varpi^{-1}.
\end{equation}
Here $k((\varpi))$ has the $\varpi$-adic absolute value, trivial on $k$, and the norm is the matrix norm induced by the supremum norm in the base vertex basis. Specialization at any real $u$ transcendental over $k$ gives the representation in Proposition~\ref{glue}.
\end{thm}

\subsection{Measuring reduced paths}
We record the argument also for use over a complex coefficient field in Section~\ref{mglue}. It uses the leading term of a matrix product as in Wise \cite[Lemma~3 and Section~4]{Wise}. For a related combination criterion see \cite[Proposition~2.1 and Section~5.2]{Uniform}.

In the path presentation of a graph of groups \cite[Chapter~I, Section~5]{Serre}, use constant invertible matrices for principal vertex letters. A traversal from a principal vertex to a terminal $K$ and back in a reduced path includes a letter outside $P$. Write this letter as $pa$ with $p\in P$ and absorb $p$ into the neighboring vertex letter. Call this entire visit one crossing. It has length one, as does an ordinary crossing. In a reduced path the turn between consecutive crossings can use the same incidence twice only if the intervening vertex letter lies outside that peripheral subgroup. Absorbing peripheral letters does not affect this condition.

\begin{lem}\label{normtest}
Suppose crossing matrices have the form $Z+uL$ with $Z,L$ constant. At each incidence specify a nonempty set of nonzero vectors in the residue space at its principal vertex. Assume that each $L$ sends some vector into the specified set at the arrival incidence, and that for each reduced turn the intervening vertex matrix followed by the next $L$ sends the incoming set into the next arrival set. Then the norm of transport along every reduced path between principal vertices is $|\varpi|^{-n}$, where $n$ is the number of crossings.
\end{lem}
\begin{proof}
Constant invertible matrices act isometrically. For each crossing, multiplication by $\varpi$ gives a matrix preserving the unit ball and reducing to $L$ modulo $\varpi$. In the order of action on vectors choose a unit input with the required first reduction, compensating for an initial constant letter if necessary. By induction the normalized product has nonzero reduction on this vector and has norm one. Undoing the normalization proves the assertion, including $n=0$.
\end{proof}

Applied to loops lifting from $o$ to $go$, the normal form theorem gives \eqref{distance}. In particular
\[
 \lim_{m\to\infty}\frac{1}{m}\log_{|\varpi|^{-1}}\|\rho_u(g)^m\|
 =\lim_{m\to\infty}\frac{d_{\mathfrak T}(o,g^m o)}{m}
 =\ell_{\mathfrak T}(g),
\]
where $\ell_{\mathfrak T}$ is translation length. For a translating element this follows by projecting to its axis, and for an element fixing a vertex the orbit is bounded. Unipotent matrices have bounded powers by the binomial formula, since the absolute value is trivial on integers. Thus every element acting unipotently fixes a vertex. Evaluation at a transcendental parameter is injective on $k[u]$, so it reflects the equations $G=I$ and $(G-I)^{\dim E}=0$. The norm formula itself is over the valued field.

\subsection{Matching the peripheral representations}
Use a vertex $v$ for each piece $N_v$ with $\chi_{\orb}(X_v)<0$, and write $H_v=\pi_1(N_v)$. Each gluing torus between such pieces has two incidences $e,\bar e$. If $e$ is at $v$ and $\bar e$ at $w$, we regard $e$ as directed from $v$ to $w$. A loop has two distinct incidences even though $v=w$. For a torus adjoining $K$ we keep just the incidence on the $N_v$ side and set $\bar e=e$. In this case the gluing identifies $P_e$ with $P$ in \eqref{Klein}.

Fix a fiber generator $z_v$ at each vertex. For an ordinary incidence, let $z'_e$ be the image of $z_w$ in $P_e$ under the gluing isomorphism. At a copy of $K$ put $z'_e=\mu(z_v)$, where $z_v$ is the local fiber. In either case write
\[
 z'_e=c_e^{p_e}z_v^{q_e},\qquad p_e\ne0,\qquad r_e=-q_e/p_e .
\]
Apply Proposition~\ref{prescribe} at each vertex with these numbers, taking $r_i=0$ on unglued boundary tori. Denote the resulting representation by $\rho_v$ on the space $E_v$ of \eqref{space}. Write $D_{0,v}$ for the corresponding graded action. Conjugating by $U_e^{-1}$ as in \eqref{peripheral}, we obtain
\begin{equation}\label{twologs}
 \log \rho_v(z_v)\ \sim\ T,\qquad
 \log \rho_v(z'_e)\ \sim\ p_e\log D_{0,v}(\gamma_e)
\end{equation}
with the same change of basis in both formulas. The second equality follows from $p_e r_e+q_e=0$.

On $K_l\otimes V_l$, the two operators in \eqref{twologs} act on separate factors. The second has the block lengths in \eqref{profile}, since $p_e\ne0$ and the logarithm preserves unipotent block lengths. The summand $C$ contributes $(1,3)$. Thus we obtain exactly the module $E_*$ in \eqref{rect}. Choose an isomorphism $B_e:E_*\to E_v$ from this decomposition, using a cyclic basis on each block of $p_e\log D_{0,v}(\gamma_e)$ and the powers of $t$ on $K_l$. In particular $B_e$ takes $B_{13}$ onto $C$ and $B_{31}$ onto $K_3\otimes V_3$. Put
\[
 A_e=U_e B_e .
\]
Then
\begin{equation}\label{chart}
 \rho_v(h)=A_e\tau_{z_v,z'_e}(h)A_e^{-1}\qquad(h\in P_e).
\end{equation}
Indeed, this holds on the two marked elements by construction. They generate a subgroup of index $|p_e|$, and the unipotent action extends uniquely to $P_e$ by \eqref{torus}.

The gluing exchanges the ordered pair of marked elements. For a terminal copy of $K$ the same assertion holds for $\mu$ since $\mu^2=1$. In both cases put
\begin{equation}\label{transport}
 X_e(u)=A_e F(u) A_{\bar e}^{-1}.
\end{equation}
The identities in Section~\ref{model} show that $X_e(u)X_{\bar e}(u)=I$ and that these matrices intertwine the two torus actions.

\begin{proof}[Proof of Theorem~\ref{tree} and Proposition~\ref{glue}]
Use $X_e(u)$ for ordinary transport from the vertex of $\bar e$ to that of $e$. At a terminal piece use identity transport on the edge and assign to $a$ the matrix
\[
 Y_e(u)=\exp\big(\tfrac12\log\rho_v(a^2)\big)X_e(u).
\]
The factors commute because $\mu$ fixes $a^2$. Thus $Y_e(u)^2=\rho_v(a^2)$ and conjugation by $Y_e(u)$ induces $\mu$ on the peripheral subgroup. This gives a representation of the path groupoid and hence of the based group. The first factor fixes both components of $\operatorname{im}(A_e N)$, as they are torus-fixed. For both types of crossing the coefficient of $u$ is therefore $A_e N A_{\bar e}^{-1}$. The entries of the constant data for generators, charts and transports generate a countable field $k\subset\R$.

For incidence $e$ specify the set of residue vectors
\[
 A_e(\alpha s^2,\beta t^2),\qquad \alpha,\beta\in k,\quad \alpha\ne0.
\]
The crossing coefficient takes $A_{\bar e}(1,0)$ into this set. For a turn from $d$ to $e$ with intervening $h\in H_v$, we need the first constant coefficient in the chart $A_e^{-1}$ of
$\rho_v(h)A_d(\alpha s^2,\beta t^2)$ to be nonzero. The $t^2$ component belongs to $E'$ and never enters $C$. On $C$, the vector $A_d(s^2,0)$ spans the square of the cusp line $L_d$. The constant coefficient of $B_{13}$ in the chart at $e$ is a nonzero invariant covector on $C$. Since the cusp acts by a single block it is proportional on squares to $w^2\mapsto\det(\ell_e,w)^2$, where $0\ne\ell_e\in L_e$. Thus the required coefficient is a nonzero multiple of
\[
 \alpha\det\big(\ell_e,\widehat j_v(\pi(h))\ell_d\big)^2
\]
for either normalized lift. By \eqref{cusp} this vanishes precisely for $e=d$ and $h\in P_e$. Lemma~\ref{normtest} gives \eqref{distance}. We need only check the vertex groups, whose actions are conjugated by transport to the base vertex.

\head{Elements of vertex groups}
In a piece with $\chi_{\orb}(X_v)<0$, the summand $C$ already gives a necessary condition for unipotence. If a lift of the base holonomy of absolute determinant one has eigenvalues $\alpha,\beta$ over $\mathbb C$, then its symmetric square has eigenvalues $\alpha^2,\alpha\beta,\beta^2$. If all three are one, the lift has two equal eigenvalues, both $1$ or both $-1$. The projective transformation is therefore trivial or parabolic. In the first case the element belongs to the fiber subgroup, which lies in every boundary group of the piece. In the second case it is conjugate into a boundary subgroup since every parabolic element of a complete finite-area hyperbolic orbifold group fixes a cusp and $P_i=\pi^{-1}(\Gamma_i)$.

For a terminal copy of $K$, every element outside $P$ conjugates $b$ to $b^{-1}$. Its matrix therefore acts by $-1$ on the line spanned by $\log\rho(b)\ne0$ under conjugation. This excludes unipotence, since conjugation by a unipotent matrix is unipotent on the space of endomorphisms.

We have also proved faithfulness. Each $H_v$ acts faithfully by Proposition~\ref{prescribe}, and the restriction to the boundary subgroup of a terminal $K$ is faithful by \eqref{chart}. The distance formula and the preceding conjugation argument exclude all remaining elements from the kernel.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{reduction}

\begin{proof}
We use the fixed collection $\mathcal T$ of minimum cardinality. Whenever the representation constructed below has dimension less than $272$, we add a trivial summand.

\head{No cutting tori}
In this case $M$ is Seifert fibered. The bound $10$ follows from \cite[Theorem~1]{Guo}. For closed $M$ this proves the assertion. When $\partial M\ne\varnothing$ we specify the boundary action as well. If $\chi_{\orb}(X)<0$, take the direct sum of the three-dimensional action on $C$ through $\pi$ and the representation
\[
 h\longmapsto
 \begin{pmatrix}\omega(\pi(h))&\ell(h)\\0&1\end{pmatrix}
\]
given by \eqref{coordinate}. The first summand detects the base group, and the second is faithful on the fiber. Boundary elements act unipotently on both summands. Conversely, the argument with $C$ in the proof of Proposition~\ref{glue} shows that every element acting unipotently is conjugate into a boundary group.

For nonnegative base orbifold Euler characteristic and nonempty boundary the possibilities are the solid torus, $T^2\times I$ and $K$, with $I=[0,1]$ \cite[Proposition~10.3.33 and Corollary~10.3.34]{Martelli}. The first two groups act by translations on $\R$ and $\R^2$, respectively. For $K$ use the faithful affine action $a(x,y)=(x+1,-y)$, $b(x,y)=(x,y+1)$, in which $a^2,b$ are independent translations. In homogeneous coordinates all translations act unipotently. In the first two cases a boundary group is the entire group. In $K$ the elements outside $\langle a^2,b\rangle$ have eigenvalue $-1$.

\head{Nonempty splitting}
Compare the reduction in \cite[Section~5.4]{Uniform}.
Every piece now has nonempty boundary. Incompressibility excludes a solid torus. A piece $T^2\times I$ can be absorbed into an adjacent collar, contradicting minimality, unless its ends are identified with one another. In this last case $M$ is a torus bundle with monodromy $B\in\GL_2(\Z)$, and we use
\[
 \Z^2\rtimes_B\Z\hookrightarrow\GL_4(\R),\qquad
 (v,n)\longmapsto
 \begin{pmatrix} B^n&v\\0&1\end{pmatrix}\oplus(2^n).
\]
The cutting torus acts by translations in the first summand and trivially in the second. For $n\ne0$ the eigenvalue $2^n$ excludes unipotence.

If two copies of $K$ are glued together, they exhaust $M$. Each has a double cover $T^2\times I$ corresponding to its boundary subgroup. Both ends map homeomorphically to the boundary torus. Gluing the two covers in a cycle gives a double cover of $M$ that is a torus bundle. Inducing the preceding representation gives dimension eight. The common torus group is normal in both Klein bottle groups and hence in their amalgam. It is the fiber torus group in the cover, so it acts unipotently on both summands of the induced representation. An element of the covering group outside the torus group has an eigenvalue different from one on the first summand. An element outside the covering group interchanges the two summands and hence has trace zero in dimension eight.

\head{The remaining pieces}
At least one piece now has base of negative orbifold Euler characteristic. Every copy of $K$ is adjacent to such a piece. On any torus between two pieces with negative base Euler characteristic the fiber slopes must be distinct. Otherwise the gluing map is isotopic to one that identifies the circle fibrations, and the fibrations extend across the torus. This would remove a torus from the chosen family. The same argument applies when two boundary components of a single piece are glued.

At a copy of $K$ the only slopes fixed by $\mu$ in \eqref{Klein} are those of $a^2$ and $b$. Both occur as regular fibers. Indeed, in the model
\[
 K=\bigl((\R^2/\Z^2)\times[-1,1]\bigr)/
 \bigl((x,y,t)\sim(x+\tfrac12,-y,-t)\bigr)
\]
the glide reflection represents $a$, and unit translation in $y$ represents $b$. The circles parallel to the $x$-axis and the $y$-axis descend to fibrations with regular fibers $a^2$ and $b$, respectively. If the neighboring slope were fixed, one of these fibrations would extend the adjacent fibration, again contradicting minimality.

Proposition~\ref{glue} gives \textup{(i)}. For each torus in \textup{(ii)}, the restriction is conjugate to \eqref{torus}, so Lemma~\ref{slopes} gives the asserted block sizes.
\end{proof}

\section{A representation of a hyperbolic piece}\label{mjets}

If $M$ is closed hyperbolic, the hyperboloid representation with a trivial summand proves Theorem~\ref{mallhyper}. Henceforth assume $M$ has at least one hyperbolic piece and $\mathcal B\ne\varnothing$. Every hyperbolic piece then has cusps. We work over $\C$ until the final restriction of scalars. A cusp is \emph{paired} if it is glued to another hyperbolic cusp, \emph{terminal} if it meets the twisted interval bundle $K$ of \eqref{Klein}, and \emph{free} otherwise. A \emph{mixed torus} in the construction joins a hyperbolic piece to a Seifert piece with negative base Euler characteristic.

Let $H$ be a compact core of an orientable complete finite-volume hyperbolic $3$-manifold with cusps, and let $j:\Gamma=\pi_1(H)\to\PSL_2(\C)$ be its holonomy. For odd $m\ge3$ set $V=\Sym^{m-1}(\C^2)$, $D=\Sym^{m-1}j$ and $L=m+2$. We deform $D$, reduce modulo $s^L$ and add one line to obtain a representation on
\[
 E_m=(V\otimes\C[s]/s^L)\oplus\C e_*,\qquad \dim E_m=(m+1)^2.
\]
The extra line allows us to prescribe a relation between the cusp logarithms. We use $m=3$ for Theorem~\ref{mallhyper} and $m=5$ for Theorem~\ref{mixed}.

\subsection{Logarithmic coordinates}
After moving a cusp to infinity, its holonomy acts on $\C$ by translations. The translation vectors define a real-linear isomorphism $H_1(T;\R)\to\C$. We call its complex-linear extension to $H_1(T;\C)$ the translation form. At each cusp choose a basis $X,Y$ of the complexified first homology of the torus with $Y$ in the kernel of the translation form. We use the same letters for the corresponding linear combinations of the peripheral logarithms, taken near the eigenvalue one. At $D$ these are $N,0$, with $N$ regular nilpotent. Fix a nondegenerate invariant symmetric form on $V$. Rescaling the weight basis at each cusp gives
\[
 Ne_k=e_{k+1},\qquad e_m=0,\qquad (e_k,e_l)=(-1)^k\mathbf 1_{k+l=m-1}
 \quad(0\le k,l<m).
\]
The signs follow from skew-adjointness of $N$.

We claim that the functions $\tr(X^k)$ for $2\le k\le m$ at all cusps are simultaneous local holomorphic coordinates on the $\SL_m(\C)$ character variety near $[D]$. For an integral basis $Z,C$ at each cusp, Menal-Ferrer and Porti \cite[Theorem~1.1]{MFP} give coordinates by the characteristic polynomials of $\exp Z$, equivalently by $\tr(\exp(qZ))$ for $1\le q<m$ by Newton's identities.

We may choose representatives holomorphically, taking the representative at the initial point to be $D$. Indeed, $D$ is irreducible by Zariski density. By Burnside's theorem choose group algebra elements acting at $D$ as the matrix units $E_{00},E_{i0},E_{0i}$ for $0\le i<m$. Nearby let $P$ be the rank-one spectral projector of the first element for the eigenvalue near one, and write $B_i,C_i$ for the other matrices. In the basis $B_i v$ for $0\ne v\in\operatorname{im}P$, the matrix of $g$ is $M(1)^{-1}M(g)$, where $M(g)_{ij}=\tr(P C_i g B_j)$. These entries depend holomorphically on the character since $P$ is a polynomial in the first matrix with holomorphic coefficients, and $M(1)=I$ at $D$.

Since $\tr Z$ is locally zero and $Z^m=0$ at $D$, the exponential series gives at $D$
\[
 d\tr(\exp(qZ))=\sum_{k=2}^m\frac{q^k}{k!}\,d\tr(Z^k).
\]
Factoring $q^2$ from each row and $1/k!$ from each column leaves a Vandermonde matrix, so this change of coordinates is invertible. For $X=aZ+bC$, write $C=F(Z)$ with $\deg F<m$, uniquely and holomorphically since $Z$ is cyclic and commutes with $C$. At $D$ we have $F(u)=\tau u$ for the cusp shape $\tau$. Thus $d\tr(X^k)=(a+b\tau)^k d\tr(Z^k)$ for $k\ge2$, since varying the coefficients of $F$ contributes only the trace of $Z^{k-1}$ times a polynomial in $Z$, which vanishes at $D$. This proves the claim as $a+b\tau\ne0$. By Newton's identities we may equally prescribe the coefficients of $\det(uI-X)$ below the trace term.

\subsection{Coupling to the extra line}
For a cocycle $v\in Z^1(\Gamma,V)$ let $v_X,v_Y$ be the upper right columns of the peripheral logarithms of $\left(\begin{smallmatrix}D(g)&v(g)\\0&1\end{smallmatrix}\right)$.

\begin{lem}\label{mhhres}
Given $c_i\in\C^\times$ at each cusp, there is a cocycle $v$ with
$v_X=c_i e_0$ and $v_Y=d_i e_{m-1}$ for some $d_i\in\C$, after changing the splitting separately at each cusp.
\end{lem}
\begin{proof}
Commutation gives $Nv_Y=0$, and a change of splitting adds any element of $NV$ to $v_X$ without changing $v_Y$. It suffices to prescribe $v_X$ modulo $NV$.

Put $k=(m-1)/2$. By Clebsch--Gordan, $\mathfrak{sl}(V)=\bigoplus_{h=1}^{m-1}\Sym^{2h}(\C^2)$. The vector $N^k$ has weight $2k$ and commutes with $N$, so it lies in the unique summand isomorphic to $V$. Fix one equivariant identification of this summand with $V$ for all cusps. The trace pairing makes these summands orthogonal and is nondegenerate on each. Thus
\[
 d\tr(X^{k+1})=(k+1)\tr(N^k\dot X)
\]
is a nonzero functional on the projection of $\dot X$ to $V$, vanishing on $NV$ by cyclicity of trace.

For a variation $\eta$ of $D$, the adjoint cocycle $\dot\eta(g)\eta(g)^{-1}$ has logarithmic value $\dot X$ at $X$. Indeed, for a generator with logarithm $Z$ its cocycle value is $\int_0^1\exp(t\operatorname{ad}Z)\dot Z\,dt$, the upper right column of $\exp\left(\begin{smallmatrix}\operatorname{ad}Z&\dot Z\\0&0\end{smallmatrix}\right)$. Extend linearly to $X$ and project to $V$. Independence of the displayed differentials at all cusps now gives surjectivity onto the direct sum of the one-dimensional quotients $V/NV$.
\end{proof}

Let $\widehat D_s$ act by a deformation $D_s$ of $D$ in $\GL_m(\C)$ on the first summand of $E_m$ and trivially on $e_*$. Write $v^\flat=(v,-)$ and put
\[
 \mathcal L(v)w=(v,w(0))e_*,\qquad \mathcal L(v)e_*=s^{m+1}v .
\]
For skew endomorphisms $B\in\mathfrak o(V)$ extend $s^{m+1}B$ by zero on $e_*$. Conjugation by $\widehat D_s$ on these operators depends only on $D$, and
\[
 [\mathcal L(v),\mathcal L(w)]=s^{m+1}(vw^\flat-wv^\flat),\qquad
 [\mathcal L(v),s^{m+1}B]=0 .
\]

\begin{lem}\label{mhhcouple}
There is a cochain $B:\Gamma\to\mathfrak o(V)$ such that for every $D_s$ the formula
\[
 \rho(g)=\exp\bigl(\mathcal L(v(g))+s^{m+1}B(g)\bigr)\widehat D_s(g)
\]
defines a representation. In the splittings of Lemma~\ref{mhhres} its logarithms are
\begin{equation}\label{mhhlogs}
 X=X_s+s^{m+1}B_X+\mathcal L(c_i e_0),\qquad
 Y=Y_s+s^{m+1}B_Y+\mathcal L(d_i e_{m-1}),
\end{equation}
where $X_s,Y_s$ are those of $D_s$ extended by zero on $e_*$ and $B_X,B_Y\in\mathfrak o(V)$ are independent of $D_s$.
\end{lem}
\begin{proof}
With $(\delta B)(g,h)=B(g)+g\cdot B(h)-B(gh)$, the two-step Baker--Campbell--Hausdorff formula gives the condition
\[
 (\delta B)(g,h)=-\tfrac12\bigl(v(g)(gv(h))^\flat-(gv(h))v(g)^\flat\bigr).
\]
The right side is a $2$-cocycle, obtained by applying the alternating map $u\otimes w\mapsto-\tfrac12(uw^\flat-wu^\flat)$ to the cup square of $v$. Its class is detected on the boundary by \cite[Theorem~0.1]{MFPtw}, since $H$ and its boundary tori are aspherical and $\mathfrak o(V)\cong\bigwedge^2 V$ is a sum of nontrivial even symmetric powers. Each summand is a nontrivial irreducible $\SL_2(\C)$-module of odd dimension, so the degree-two restriction theorem applies to each of them. Changing the splitting on a cusp amounts to conjugating by $\exp\mathcal L(w)$. For the normalized cocycle and constant deformation, take the logarithms
\[
 N+\mathcal L(c_i e_0),\qquad \mathcal L(d_i e_{m-1})+s^{m+1}c_i d_i J,
 \qquad J=\sum_{k=0}^{m-2} E_{k,k+1}.
\]
Here $E_{ij}e_k=\delta_{jk}e_i$. The matrix $J$ is skew and $[N,J]=E_{m-1,m-1}-E_{00}$ cancels the coupling bracket after multiplication by $s^{m+1}c_i d_i$. In fact $e_0^\flat$ and $e_{m-1}^\flat$ select the last and first coordinates, respectively, so the coupling bracket is $s^{m+1}c_i d_i(E_{00}-E_{m-1,m-1})$. Expressing the two integral generators in the $X,Y$ basis and exponentiating the corresponding linear combinations gives a local lift. Its projection modulo the skew correction recovers the given peripheral cocycle, so its skew term is a local solution for $B$. The class vanishes globally, and the equation for $B$ is independent of $D_s$. In taking logarithms, brackets with $X_s,Y_s$ use only their constant terms $N,0$. Modulo $s^{m+1}\mathfrak o(V)$ the coupling terms are exactly those of Lemma~\ref{mhhres}, proving \eqref{mhhlogs}.
\end{proof}

In the order $V,\C e_*,sV,\ldots,s^{m+1}V$ the matrices are block lower triangular with diagonal actions $D,1,D,\ldots,D$. In particular all peripheral images are unipotent.

\subsection{Prescribing the cusp polynomials}
Choose a homomorphism $\chi:\Gamma\to\R$ nonzero on every cusp group. Indeed, the image in $H^1(\partial H;\R)$ is Lagrangian by Poincar\'e--Lefschetz duality, so it cannot be supported on a proper subset of the tori by dimension. Avoiding finitely many proper subspaces gives $\chi$. Extend the restrictions complex linearly and put
\[
 \beta=\chi(Y),\qquad t=\beta s,\qquad a=\chi(X)/\beta .
\]
Indeed $Y$ spans the kernel of the translation form, whose real and imaginary parts are independent. No nonzero real covector vanishes on this complex line, so $\beta\ne0$. Multiplication by $t$ kills $e_*$.

For the block $\widehat X=X_s+s^{m+1}B_X$ on $V\otimes\C[s]/s^L$ we prescribe the characteristic polynomial $P$ modulo $t^L$ with leading homogeneous part
\[
 P_0(u,t)=u^m-mat u^{m-1}+\sum_{k=2}^m p_k u^{m-k}t^k.
\]
At paired and terminal cusps we allow further terms of total degree $m+r$ for even $2\le r\le m-1$, of $u$-degree at most $m-2$ and $t$-degree at most $m+1$. At free cusps take $P=P_0$.

Set $\Delta_i(u)=[\epsilon]\det(uI-N-\epsilon B_X)$, where brackets extract a coefficient. Skew-adjointness and odd $m$ make $\Delta_i$ odd, of degree at most $m-2$ since $\tr B_X=0$. Use the simultaneous coordinates to prescribe the first logarithms of a holomorphic $\SL_m(\C)$ deformation by the polynomials
\[
 \widetilde P_i(u,s)=P(u+at,t)-s^{m+1}\Delta_i(u).
\]
The trace term vanishes and all other nonleading coefficients are $O(s^2)$. Twisting by $\exp(s\chi)$ gives $D_s$, adding $atI,tI$ to the two logarithms. The correction $s^{m+1}B_X$ then adds $s^{m+1}\Delta_i(u)$ to the first polynomial modulo $s^{m+2}$, cancelling the subtracted term since $\Delta_i(u-at)\equiv\Delta_i(u)\pmod{s}$. Thus $\widehat X$ has polynomial $P$.

The identity $\widetilde P_i(-u,-s)=-\widetilde P_i(u,s)$ and self-duality at zero imply $D_{-s}^*\cong D_s$ for small $s$. Indeed the untwisted characters agree by the coordinate theorem, the representations remain irreducible, and twisting respects the symmetry. Before truncation, write $Y_s=f(X_s,t)$ on the first summand by cyclicity, with $\deg_u f<m$ and holomorphic coefficients. Uniqueness gives $f(-u,-t)=-f(u,t)$. Since $f(u,0)=0$ and the untwisted deformation starts in order two, we have
\begin{equation}\label{mhhodd}
 f(u,t)=t+O((u,t)^3)
\end{equation}
in total degree.

\subsection{The local algebra}
The vectors $\widehat X^j e_0$ for $0\le j<m$ are a basis over $\C[t]/t^L$ by reduction modulo $t$. They equal $X^j e_0$ in this range since $e_0^\flat$ selects the last coordinate. At the next power \eqref{mhhlogs} and Cayley--Hamilton give
\[
 P(X,t)e_0=c_i e_*,\qquad XP(X,t)e_0=\delta_i t^{m+1}e_0,\qquad
 \delta_i=c_i^2/\beta^{m+1}.
\]
Indeed, the projection of $X^m e_0$ onto the extra line is $c_i e_*$, while $Xe_*=s^{m+1}c_i e_0$. Since $t$ annihilates the extra line and $\mathcal L(v)$ commutes with multiplication by $t$, these are relations between commuting operators. Thus $E_m$ is the regular module of
\begin{equation}\label{moddring}
 \C[u,t]/(tP,\ uP-\delta_i t^{m+1}),
\end{equation}
with $X$ acting by $u$. Indeed $t^{m+2}=0$ by multiplying the second relation by $t$, and $u^{m+1}\in(t)$, so $(u,t)$ is nilpotent. Reduction in $u$ gives a spanning set $u^jt^k$ for $0\le j<m$, $0\le k\le m+1$, together with $P$. Acting on $e_0$ it gives a basis.

Commutation in \eqref{mhhlogs} gives $[N,B_Y-c_i d_i J]=0$, hence $B_Y=c_i d_i J+h_i(N)$ with $h_i$ odd of degree less than $m$ by cyclicity and skew-adjointness. Since $Y$ commutes with $X,t$, it acts by multiplication by $Ye_0$. Using $Je_0=0$ and $f(X_s,t)=f(\widehat X,t)$ modulo $s^L$ since $f(u,0)=0$, we obtain
\begin{equation}\label{moddy}
 f(u,t)+(d_i/c_i)P(u,t)+\beta^{-m-1}t^{m+1}h_i(u).
\end{equation}
This is odd with linear part $t$. The substitution fixing $u$ and sending $t$ to \eqref{moddy} has a formal inverse, which truncates by nilpotence. Thus the two logarithms generate the algebra. More precisely, they present it as the quotient of $\C[[u,y]]$ by the two relations in \eqref{moddring} after substituting the inverse series for $t$. Completion does not change this finite-dimensional local algebra.

\begin{lem}\label{morthogonal}
The representation on $E_m$ preserves a nondegenerate symmetric bilinear form.
\end{lem}
\begin{proof}
Since $D_{-s}^*\cong D_s$, the equations $D_s(g)^{\mathsf t}Q(s)D_{-s}(g)=Q(s)$ on a finite generating set have a one-dimensional solution space. Fixing one nonzero entry gives a holomorphic solution with $Q(0)$ the original form on $V$. Average with $Q(-s)^{\mathsf t}$ to ensure $Q(s)=Q(-s)^{\mathsf t}$. Put
\[
 \langle w+a e_*,w'+b e_*\rangle=[s^{m+1}]\,w(s)^{\mathsf t}Q(s)w'(-s)-ab.
\]
This form is symmetric since $m+1$ is even. Its opposite layers pair by $\pm Q(0)$ and higher terms vanish, so it is nondegenerate. It is preserved by $\widehat D_s$, and both $\mathcal L(v)$ and $s^{m+1}B$ are skew since $\langle s^{m+1}v,w\rangle=(v,w(0))$ and $\langle e_*,e_*\rangle=-1$. Hence $\rho$ preserves it.
\end{proof}

\section{Gluing two hyperbolic cusps}\label{mhhmatch}

On a paired torus let $\lambda_i,\lambda_j$ be the translation forms of the two complete holonomies. Their projective classes lie in opposite half-planes, since the gluing reverses orientation. Take the dual basis $U,T$ of the complexified homology, allowing each vector to be rescaled before applying Section~\ref{mjets}. Use $(X,Y)=(U,T)$ at $i$ and $(T,U)$ at $j$. At a free cusp with integral basis $z,c$ and cusp shape $\tau$ use $(X,Y)=(z,c-\tau z)$. In both cases no nonzero real character of the torus vanishes on $Y$.

\begin{prop}\label{mjetprop}
Fix the real characters of Section~\ref{mjets}, one per piece. For each odd $m\ge3$ the representations of Section~\ref{mjets} on $E_m$ can be chosen to agree up to conjugacy at every paired torus, including self-gluings. At a terminal cusp the action of the torus admits an involution realizing $\mu$ from \eqref{Klein}. This involution can be chosen to preserve the symmetric form of Lemma~\ref{morthogonal} up to sign. At each free cusp we may independently prescribe any $\delta_i\ne0$ and any homogeneous $P_0$ of degree $m$ with leading terms $u^m-mat u^{m-1}$ as a polynomial in $u$. There $X,Y$ act by multiplication by $u$ and $t+O((u,t)^3)$ on
\begin{equation}\label{moddfree}
 \C[u,t]/(tP_0,\ uP_0-\delta_i t^{m+1}).
\end{equation}
\end{prop}

\begin{proof}
The assertion at free cusps follows from \eqref{moddring} and \eqref{moddy} by taking $P=P_0$ and choosing $c_i$ with $c_i^2=\delta_i\beta^{m+1}$. For a terminal cusp, compare the action on that cusp with the same action precomposed with $\mu$. We initially treat these as two formal incidences of a paired torus. Since $\det\mu=-1$, their translation forms again lie in opposite half-planes. We impose the constraint that the two incidences use the same cusp data in Step~4. At a paired torus we use the common variables $u,t$ for the logarithms of $U,T$ on both sides. The second local parameter $\beta s$ of Section~\ref{mjets} is recovered from these logarithms by inverting \eqref{moddy} in the local order. By \eqref{moddring} and \eqref{moddy}, each side is the regular module of a quotient of $\C[[u,t]]$. It suffices to make the two defining ideals equal. We first match their lowest homogeneous terms and then correct one even degree at a time.

\head{Step 1. Matching the leading forms}
Before rescaling, write $a_i=\chi_i(U)/\chi_i(T)$ and $a_j=\chi_j(T)/\chi_j(U)$ for the ratios of the restricted characters. Both are nonzero. Here $\chi_i,\chi_j$ denote the restrictions to the two incidences, even in a self-gluing. The projective coordinate $[c\lambda_i+d\lambda_j]\mapsto c/d$ takes the real projective line to a circle separating $0$ and $\infty$, because these two points correspond to the translation forms in opposite half-planes. Each ray from zero meets this circle exactly once. Both $a_i$ and $1/a_j$ lie on this circle. If $a_i a_j$ is positive real, these points lie on the same ray and hence coincide.

Rescaling $U$ multiplies the two ratios by reciprocal factors. Choose $a^2=a_i a_j$ and replace $U$ by $(a/a_i)U$. Both ratios now equal $a$. Thus $A=-ma$ lies outside $[-2,2]$, since $a^2$ is either $1$ or not positive real and $m\ge3$. The roots of $\theta^2-A\theta+1=0$ are reciprocal and have distinct moduli. Put
\[
 R_0=1,\quad R_1=A,\quad R_{k+1}=A R_k-R_{k-1},\qquad
 P_0(u,t)=\sum_{k=0}^m R_k u^{m-k}t^k .
\]
All $R_k$ are nonzero since $R_k=(\theta^{k+1}-\theta^{-k-1})/(\theta-\theta^{-1})$. Use $P_0(u,t)$ at $i$, $P_0(t,u)$ at $j$, and $\delta_i=\delta_j=-R_{m+1}$. This fixes the choices of $c_i$ up to sign. For a terminal cusp take $U,T$ dual to $\lambda_i,\lambda_i\circ\mu$. Then $T=\mu U$ and $U=\mu T$. On the second incidence the character is $\chi_i\circ\mu$, so $a_j=a_i$. Choose $a=a_i$ and make no rescaling. The two local ordered bases now agree on the actual cusp, and we choose just one $c_i$. Fix the signs and the cochains of Lemmas~\ref{mhhres} and~\ref{mhhcouple} on every piece.

Set $\Phi=R_m u-R_{m+1}t$, $\Psi=\Phi(t,u)$. The recurrence gives
\[
 uP_0(t,u)=\Phi P_0(u,t)+R_m R_{m+1}t^{m+1},
\]
by comparing coefficients using $R_m R_{m-k}-R_{m+1}R_{m-k-1}=R_k$ with $R_{-1}=0$. Thus on the first side we may replace the second relation in \eqref{moddring} by $R_m$ times that relation minus $R_{m+1}$ times the first. On the other side do the same and reverse the order. Both changes of generators are invertible since $R_m\ne0$. The resulting pairs have the same leading forms
\[
 F=tP_0(u,t),\qquad G=uP_0(t,u).
\]

\head{Step 2. The correction at one degree}
Use the inverse substitution from \eqref{moddy} to express each pair of relations in the common variables. This substitution is odd with identity linear part in the local order. Thus both columns of relations are even and start with $(F,G)^{\mathsf t}$.

Let $B=\C[u,t]/(F,G)$. By Step~1 this is the algebra in \eqref{moddring} with $P=P_0$ and $\delta_i=-R_{m+1}$. It has basis
\[
 P_0,\qquad u^jt^k\quad(0\le j<m,\ 0\le k\le m+1).
\]
In particular $B$ vanishes above degree $2m$, and $u^{m+2}=t^{m+2}=0$ by symmetry. The associated graded algebra on each side is a quotient of $B$. Hence in either local algebra $\mathfrak m^{2m+1}=\mathfrak m^{2m+2}$ for the maximal ideal $\mathfrak m$. By \eqref{moddring} this ideal is nilpotent, so $\mathfrak m^{2m+1}=0$. Both defining ideals therefore contain $(u,t)^{2m+1}$.

Suppose the two columns agree below degree $h=m+1+r$, where $r$ is even and $2\le r\le m-1$. Let $b\in B_h\oplus B_h$ be the class of the degree-$h$ part of the first column minus the second. If $b=0$, this difference is $H(F,G)^{\mathsf t}$ for a matrix $H$ of forms of degree $r$. Multiplying the first column by $I_2-H$ makes the columns agree through degree $h$. This matrix is invertible over $\C[[u,t]]$ and preserves parity. Thus it remains to make $b$ zero.

Put $n=m-r$ and let $S_j$ denote the binary forms of degree $j$. The available changes in the two cusp polynomials include
\[
 p\in\mathcal P=u^{r-1}t^{r+2}S_{n-1},\qquad
 q\in\mathcal Q=t^{r-1}u^{r+2}S_{n-1}.
\]
The $u$-degree of $p$ is at most $m-2$ and its $t$-degree at most $m+1$, as required in Section~\ref{mjets}. The same bounds apply to $q$ with the variables interchanged.

We must account for the possible effect of changing one cusp polynomial on the other cusps of the same piece. Both changes are divisible by the $(r+2)$nd power of the local second variable. Hence all prescribed coordinates are unchanged modulo $s^{r+2}$. By holomorphic dependence, so are the coefficients of $f$ at every cusp. The cochains fixed in Step~1 do not vary. Consequently \eqref{moddy} and its inverse change only in total degree at least $r+2$. Substitution into a relation starting in degree $m+1$ first affects degree $m+r+2=h+1$ or higher.

Only the direct changes in the polynomials contribute at degree $h$. Applying the changes of generators from Step~1, we obtain the change
\begin{equation}\label{variation}
 \mathcal L_h(p,q)=
 \begin{pmatrix}t p-\Psi q\\ \Phi p-u q\end{pmatrix}
 \quad\text{in } B_h\oplus B_h .
\end{equation}
The minus signs come from subtracting the second column. All subsequent changes of generators have identity constant term. Thus \eqref{variation} applies independently at every paired torus, including a self-gluing of two distinct cusps. At a terminal cusp it applies with the two changes related by interchange of the variables.

\head{Step 3. Surjectivity of the correction map}
Multiplication into $B_{2m}=\C u^{m-1}t^{m+1}$ identifies $S_{n-1}$ with the dual of $B_h$. Indeed, $\dim B_h=n$ by the basis above, and for $p_i=u^{m-2-i}t^{r+2+i}\in\mathcal P$,
\[
 (up_i)u^{n-1-j}t^j=u^{m+n-2-i-j}t^{r+2+i+j}
 \qquad(0\le i,j<n).
\]
The product vanishes for $i+j>n-1$ and equals the top generator for $i+j=n-1$. This gives a triangular pairing after reversing one order. Since $t^n\mathcal P=0$, the annihilator of $\mathcal P$ in $S_n=uS_{n-1}\oplus\C t^n$ is $\C t^n$. By symmetry that of $\mathcal Q$ is $\C u^n$.

Suppose $(f,g)\in S_{n-1}^2$ annihilates the image of $\mathcal L_h$. Pairing it with \eqref{variation} gives
\[
 p(tf+\Phi g)-q(\Psi f+ug)=0\quad\text{in } B_{2m}
\]
for all $p,q$. The two annihilator computations give polynomial identities
\[
 tf+\Phi g=\alpha t^n,\qquad \Psi f+ug=\gamma u^n
\]
for scalars $\alpha,\gamma$. At $(u,t)=(\theta,1)$ the formula for $R_k$ gives $\Phi=-\theta^{-m-1}$ and $\Psi=-\theta^{m+2}$. The second row is then $-\theta^{m+2}$ times the first, so $\gamma=-\alpha\theta^{m+2-n}$ for both roots. Their moduli differ, forcing $\alpha=\gamma=0$. The determinant $ut-\Phi\Psi$ has nonzero $u^2$ coefficient $R_mR_{m+1}$, whence $f=g=0$.

Thus $\mathcal L_h$ is onto. Both spaces have dimension $2n$, so $\mathcal L_h$ is an isomorphism. At each ordinary paired torus choose $(p,q)$ with $\mathcal L_h(p,q)=-b$, then apply the invertible matrix in Step~2. 
\head{Step 4. The symmetry at a terminal cusp}
Write $\sigma f(u,t)=f(t,u)$ and $\tau(f,g)=(\sigma g,\sigma f)$. Keep the two columns of generators in the form $D,\tau D$. This holds initially because the second comparison uses the same cusp with its two logarithms interchanged and the generator order reversed. The leading column $D_0=(F,G)^{\mathsf t}$ is fixed by $\tau$, so $\sigma$ acts on $B$. The degree-$h$ difference satisfies $\tau b=-b$. By \eqref{variation},
\[
 \mathcal L_h(\sigma q,\sigma p)=-\tau\mathcal L_h(p,q).
\]
If $\mathcal L_h(p,q)=-b$, then $\mathcal L_h(\sigma q,\sigma p)=\tau b=-b$. Uniqueness gives $q=\sigma p$, as required for a change of the one actual cusp polynomial. At each degree we make these changes simultaneously at all paired and terminal cusps. By Step~2 a change at any other cusp has no effect through degree $h$.

After this change the remaining difference in degree $h$ before reduction modulo $(F,G)$ is $H D_0$ for a matrix $H$ homogeneous of degree $r$. It is anti-invariant under $\tau$. Replace $D$ by $(I-H/2)D$ and the other column by its $\tau$-image. This cancels the difference in degree $h$ and preserves the symmetry for the next step. The two columns agree through degree $2m$ after finitely many steps. In this argument the same prescription is used at a terminal cusp at every stage, so changes of the inverse series on the two incidences are always related by interchange.

All ideals now match since they contain $(u,t)^{2m+1}$. The regular modules identify the logarithms, hence the torus actions. At a terminal cusp the ideal is invariant under $\sigma$. The induced linear involution $L$ on its regular module realizes $\mu$ on the peripheral group.

\head{Step 5. The symmetric form}
Let $\dagger$ denote adjoint for the nondegenerate symmetric form of Lemma~\ref{morthogonal}. Since the torus preserves the form and $L$ realizes $\mu$, $H=L^\dagger L$ commutes with the torus. The commutant of the torus consists of multiplications in the local algebra, since the two logarithms generate that algebra on its regular module. In particular $H$ is multiplication by a unit. We have $LHL=H^{-1}$ since $L^2=I$. Conjugation by $L$ acts as $\sigma$ on the algebra, so the residue $\epsilon$ of $H$ satisfies $\epsilon^2=1$. Put
\[
 D=(\epsilon^{-1}H)^{-1/2},\qquad J=LD ,
\]
using the finite binomial series with constant term one. Then $D^\dagger=D$ and $LDL=D^{-1}$. Thus $J^2=I$, $J^\dagger J=\epsilon I$, and $J$ still realizes $\mu$.
\end{proof}

\section{The torus representations at a Seifert piece}\label{mnotation}

We now consider the tori incident to a Seifert piece with negative base Euler characteristic. At a mixed torus take an integral basis $z,c$ with $z$ the Seifert fiber. On the hyperbolic side write $X=\log\rho(z)$ and $Y=\log\rho(c)$. The second logarithm of Proposition~\ref{mjetprop} is then $Y-\tau X$. To extend the torus action over the Seifert piece we need the Jordan blocks of $X$ and the action of $Y$ on their multiplicity spaces.

\subsection{Two representations of the hyperbolic piece}
Apply Proposition~\ref{mjetprop} twice with $m=5$. Denote the resulting $36$-dimensional representations by $C$ and $B$. At each mixed torus $X$ acts by multiplication by $x$ on
\[
 \C[x,t]/(tP,\ xP-\delta t^{m+1}).
\]
We may choose $\delta\ne0$ and the homogeneous polynomial $P$ independently at each such torus, subject to $P=x^m-ma tx^{m-1}+\cdots$. Here $a$ is fixed by the character and may vanish. At unglued cusps any admissible choice suffices.

\head{Choice $C$}
Set $R_0=1$, $R_1=-5a$ and $R_k=R_1 R_{k-1}-z_0 R_{k-2}$ for $2\le k\le6$. Choose $z_0\ne0$ with $R_6\ne0$, possible since the coefficient of $z_0^3$ in $R_6$ is $-1$. Put $P=\sum_{k=0}^5 R_k x^{5-k}t^k$ and $\delta=-R_6$. Since $t^7=0$, the identity
\[
 (x-R_1t)(xP+R_6t^6)+z_0t(tP)
 =x^7+(z_0R_5-R_1R_6)t^7
\]
gives $x^7=0$. Reducing twice by $tP=0$ gives $x^6t^4=(R_1^2-R_2)x^4t^6=z_0x^4t^6\ne0$ by the basis of \eqref{moddring}. Thus $x^6t^j$ for $0\le j\le4$ are independent by homogeneity. There are six blocks since the quotient by $x$ is $\C[t]/(t^6)$. At least five have length seven. Since $5\cdot7+1=36$, the remaining block has length one.

\head{Choice $B$}
We want four strings of length eight and two of length two. Choose $\lambda,\kappa\in\C^\times$ and monic homogeneous forms $H,Q$ of degrees three and four such that
\begin{equation}\label{mrs}
 x^6(x-\lambda t)-\kappa t^7=H(x,t)Q(x,t),\qquad
 H=x^3+5atx^2+\cdots .
\end{equation}
If $a\ne0$, choose three roots of $z^7-z^6-1$ with nonzero sum. This is possible since the sum of all seven roots counted with multiplicity is one. Multiply all seven roots by a common scalar $b$ so that the three chosen roots now sum to $-5a$. Taking their monic cubic as $H(x,1)$ gives \eqref{mrs} with $\lambda=b$ and $\kappa=b^7$. If $a=0$, choose $c^2=-1/3$ and take $H=x^3+xt^2+ct^3$, $\lambda=2c$ and $\kappa=-c/3$. Indeed, modulo $H(z,1)$ one has $z^6(z-2c)=-c/3$.

Since $Q(\lambda,1)Q(0,1)\ne0$, put
\[
 \delta=-\lambda^2 Q(\lambda,1),\qquad
 P=\frac{x^2Q+\delta t^6}{x-\lambda t}.
\]
This is a monic quintic. The coefficient of $x^3t$ in $Q$ is $-\lambda-5a$, so the coefficient of $x^4t$ in $P$ is $-5a$. The defining ideal is $(tP,x^2Q)$. By \eqref{mrs},
\[
 (x-\lambda t)(\delta x^6-\kappa tP)=(\delta H-\kappa tx^2)Q .
\]
Thus $Q$ divides $\delta x^6-\kappa tP$ since $x-\lambda t$ is coprime to $Q$. Multiplying by $x^2$ gives $x^8=0$ in the quotient. Modulo $x$, the elements $1,t,t^2,t^3,Q,tQ$ form a basis of $\C[t]/(t^6)$. They generate over $\C[x]$ by nilpotence. The last two are killed by $x^2$. Since $4\cdot8+2\cdot2=36$, these strings have the required lengths.

\head{The complementary logarithm}
Write $J_l=\C[x]/(x^l)$. With the grading of Section~\ref{common}, the $\C[x]$-linear maps $J_l\to J_m$ have a basis
\begin{equation}\label{mcentralpositions}
 1\longmapsto x^j,\qquad \max(0,m-l)\le j<m,\qquad
 \deg=2j+l-m\ge |l-m|.
\end{equation}
Since $Y$ commutes with $X$ and the two lengths in each representation differ by at least two, every positive-degree term of $Y$ raises degree by at least two.

For $F=C$ or $B$, the action of $Y$ on $F/XF$ is multiplication by $t+O(t^3)$, a single block. If $h$ is the shorter length, the subspace $(\ker X^h+XF)/XF$ and the quotient by it give the multiplicity spaces for the shorter and longer lengths, respectively. The induced actions are the degree-zero blocks of $Y$. Each is a single block since a single Jordan block has a unique invariant subspace of each dimension. Writing $(l,b)$ for a block of size $b$ on the multiplicity space of length $l$, we obtain
\[
 \mathcal C=\{(7,5),(1,1)\},\qquad
 \mathcal B_{\rm blocks}=\{(8,4),(2,2)\}.
\]

\subsection{The two tensor products}
The lifting argument in Section~\ref{mlift} uses maps between blocks of consecutive lengths. The tensor square of $C$ supplies the odd lengths and $C\otimes B$ the even ones.

\begin{lem}\label{mtensorprofile}
On each hyperbolic piece put $E=(C\otimes C)\oplus(C\otimes B)$, of dimension $N=2\cdot36^2=2\,592$. At every mixed torus there is a decomposition
\begin{equation}\label{mraw}
 E=\bigoplus_{l=1}^{14}J_l\otimes V_l,\qquad d_l=\dim V_l,
\end{equation}
with peripheral logarithms
\begin{equation}\label{mmixed}
 \log\rho(z)=T,\qquad \log\rho(c)=Y_0+Y_{\ge2},\qquad
 Y_0|_{J_l\otimes V_l}=I\otimes B_l .
\end{equation}
Here $T$ is multiplication by $x$ and $Y_{\ge2}$ raises degree by at least two. Table~\ref{mprofiles} gives $d_l$, the partition $\mathcal P_l$ of Jordan block lengths of $B_l$ and its number $p_l$ of parts.
\end{lem}

\begin{proof}
Realize $(l,b)$ as $\Sym^{l-1}(\C^2)\otimes\Sym^{b-1}(\C^2)$ for $\mathfrak{sl}_2\oplus\mathfrak{sl}_2$, with raising operators $X$ and the degree-zero part of $Y$. The first weight of $x^j\in J_l$ is its degree $2j-l+1$. On tensor products the logarithms add, so the higher terms still raise total degree by at least two. Clebsch--Gordan decomposition respects the grading and gives, for $(l,b)\otimes(l',b')$, the pairs
\[
 (l+l'-1-2i,\ b+b'-1-2j),
 \qquad 0\le i<\min(l,l'),\quad 0\le j<\min(b,b').
\]
Apply this rule to all four pairs in each tensor product. Each resulting pair $(l,b)$ contributes one part $b$ to $\mathcal P_l$. For instance, row two receives $8,6,4,2$ from $(7,5)\otimes(8,4)$ and a second $2$ from $(1,1)\otimes(2,2)$. Summing $l d_l$ gives $2\,592$.
\end{proof}

\subsection{Tori between Seifert pieces}
Here the two fiber logarithms must be interchangeable. For each $l$ we use the partition $\mathcal Q_l$ in Table~\ref{mprofiles}.

\begin{table}[ht]
\caption{Partitions on the multiplicity spaces of the fiber logarithm.}\label{mprofiles}
\centering
\small
\setlength{\tabcolsep}{10pt}
\begin{tabular}{rrrll}
\hline
$l$ & $d_l$ & $p_l$ & $\mathcal P_l$ (mixed torus) & $\mathcal Q_l$ (two Seifert sides)\\
\hline
1 & 26 & 6 & $(9,7,5,3,1,1)$ & $(11,7,6,1,1)$\\
2 & 22 & 5 & $(8,6,4,2,2)$ & $(14,8)$\\
3 & 25 & 5 & $(9,7,5,3,1)$ & $(13,12)$\\
4 & 20 & 4 & $(8,6,4,2)$ & $(14,6)$\\
5 & 25 & 5 & $(9,7,5,3,1)$ & $(13,12)$\\
6 & 30 & 6 & $(8,6,6,4,4,2)$ & $(14,11,4,1)$\\
7 & 35 & 7 & $(9,7,5,5,5,3,1)$ & $(13,11,10,1)$\\
8 & 34 & 7 & $(8,6,6,4,4,4,2)$ & $(14,9,9,2)$\\
9 & 25 & 5 & $(9,7,5,3,1)$ & $(9,8,8)$\\
10 & 20 & 4 & $(8,6,4,2)$ & $(13,7)$\\
11 & 25 & 5 & $(9,7,5,3,1)$ & $(11,7,6,1)$\\
12 & 20 & 4 & $(8,6,4,2)$ & $(12,5,3)$\\
13 & 25 & 5 & $(9,7,5,3,1)$ & $(10,7,5,3)$\\
14 & 20 & 4 & $(8,6,4,2)$ & $(8,6,4,2)$\\
\hline
\end{tabular}
\end{table}

Let $b_{lm}$ be the multiplicity of $m$ in $\mathcal Q_l$. The entries satisfy
\begin{equation}\label{msymcount}
 b_{lm}=b_{ml},\qquad \sum_m m b_{lm}=d_l,\qquad
 \sum_m b_{lm}\le p_l .
\end{equation}
We take the two fiber logarithms to be multiplication by $x$ and $y$ on
\begin{equation}\label{mrectangle}
 \bigoplus_{l,m=1}^{14}\bigl(\C[x,y]/(x^l,y^m)\bigr)^{\oplus b_{lm}} .
\end{equation}
By symmetry, exchanging the fibers preserves this module up to isomorphism. Both $\mathcal P_1$ and $\mathcal Q_1$ contain a part of size seven. We distinguish one such part at every boundary component. Section~\ref{mglue} uses it to detect elements outside a peripheral subgroup.

\section{Representations of the base orbifold}\label{mbase}

We construct actions on the multiplicity spaces in \eqref{mraw} with either partition in Table~\ref{mprofiles} at each boundary component. Take $X,\Gamma,\omega$ as in Section~\ref{prelim}, allowing $X$ to be nonorientable. We work with complex modules. The pairing of Lemma~\ref{pair} is bilinear, without complex conjugation. Formula \eqref{dimension} and the surjectivity assertion of Corollary~\ref{cohom} apply with the same twist by $\omega$.

\subsection{Simple modules and extensions}
For modules $A,B$ write
\[
 p(A,B)=\dim\Pa(\Hom(A,B)).
\]
Let $p_0(A,B)$ be the right side of \eqref{dimension} for $\Hom(A,B)$ without the two invariant terms. Then $p_0$ is symmetric and superadditive in each argument, by left exactness of the fixed space functor. We use $A_j$ for the complexification of the holonomy module of dimension $j$, with $A_1=\C$.

\begin{lem}\label{msimple}
There are infinitely many pairwise inequivalent simple modules $F_7,F_8$ with the local classes of $A_7,P$ respectively, where $P$ is the eight-dimensional module of Proposition~\ref{baseprop}. If $X\ne D^2(2,3)$, the same holds for $F_5$ with the local classes of $A_5$. The subscripts give the dimensions, and the cusp action is a single block in each case. For $X=D^2(2,3)$ there are also infinitely many simple modules $F'_8$ with the cone classes of $P$ and cusp partition $(7,1)$. When $\omega\ne1$ we can make these choices so that $\Hom_\Gamma(Y,Z(\omega))=0$ for any two chosen modules, allowing $Y,Z$ also to be $A_1,A_3,A_7$.
\end{lem}

\begin{proof}
For dimension seven use Lemma~\ref{deform} and its proof. In dimension eight use the deformation of $P_0$ in Section~\ref{module}. For $F'_8$ start instead with the extension of $A_3$ by $A_5$ with local parameter $t$. Its block sizes are $7,1$, and \eqref{codim} gives codimension at least $2-1=1$. Thus an absolutely irreducible deformation exists with these classes.

Here are the dimension checks for varying the simple modules. Let $h_q(A,B)$ be the dimension of the fixed space on $\Hom(A,B)$ at a cone of order $q$. In the order $A_3,A_5,A_7,P$ the matrices of these numbers satisfy
\[
 h_2=\begin{pmatrix}5&7&11&12\\7&13&17&20\\11&17&25&28\\12&20&28&32\end{pmatrix},\quad
 h_3=\begin{pmatrix}3&5&7&8\\5&9&11&14\\7&11&17&18\\8&14&18&22\end{pmatrix},\quad
 h_q\le\begin{pmatrix}3&3&5&6\\3&7&9&10\\5&9&13&14\\6&10&14&16\end{pmatrix}.
\]
The last inequality holds entrywise for $q\ge4$. These counts follow from the weight intervals in Section~\ref{module}, using $A_5\oplus A_3$ at the cones for $P$. Put $n=\dim A\dim B$ and $c=\min(\dim A,\dim B)$ for single cusp blocks. For a disk with at least three cones, for $\chi(|X|)=0$, and for $\chi(|X|)<0$, the bounds are $2n-3h_2-c$, $n-h_2-2c$ and $n-3c$, respectively. For a disk with two cones use $n-h_q-h_{q'}-c$. In particular $p(\End A_5)>0$ off $D^2(2,3)$ and $p(\End P)>0$ in all cases, where $p$ on one argument denotes the dimension in Corollary~\ref{cohom}. For $F'_8$ the cusp centralizer has dimension ten, so $p(\End F'_8)=64-32-22-10+2=2$.

By \eqref{ambient} the local dimension at each of these simple points exceeds the orbit dimension. The argument of Lemma~\ref{deform} gives arbitrarily many inequivalent choices. For $\omega\ne1$ take small neighborhoods as there, using the twisted vanishing at the starting points. Equivalence after complexification would yield a nonzero real intertwiner by taking real or imaginary parts.
\end{proof}

Write $J_\lambda=\bigoplus_j J_{\lambda_j}$ for a partition $\lambda$, using the variable $x$ for the cusp logarithm. We append zeros to partitions when needed.

\begin{lem}\label{mpartition}
If $\lambda_j\ge\nu_j\ge\lambda_{j+1}$ for all $j$ and $q=|\lambda|-|\nu|>0$, there is an exact sequence
\[
 0\longrightarrow J_\nu\longrightarrow J_\lambda\longrightarrow J_q\longrightarrow0 .
\]
If $|\lambda|=qk$, $\lambda$ has at most $k$ parts and $\lambda_1>q$, we can take successive quotients $J_q$ so that each remaining kernel of dimension at least $2q$ has largest part greater than $q$.
\end{lem}
\begin{proof}
Put $b_j=\lambda_j-\nu_j$ and send the generators $e_j$ of $J_\lambda$ to $x^{\sum_{i<j}b_i}$ in $J_q$. This is well defined since $\sum_{i\ge j}b_i\le\lambda_j$. The strings generated by $x^{b_j}e_j-e_{j+1}$, with the final $e_{j+1}=0$, lie in the kernel. Their lengths are $\nu_j$ because $\nu_j\ge\lambda_{j+1}$. Successive projection to the summands gives independence, and the lengths sum to the dimension of the kernel.

For the second assertion distribute $q$ units among the $b_j$ starting with the last part and using each capacity $\lambda_j-\lambda_{j+1}$ before moving left. If there are $k$ parts, the smallest is at most $q$ and disappears. The kernel has at most $k-1$ parts. Its largest part is $\min(\lambda_1,\lambda_1+\lambda_2-q)$. For $k>2$ the average of the two largest parts is greater than the average of all $k$ parts, counting zeros, so this minimum exceeds $q$. Iterate until a single $J_q$ remains.
\end{proof}

\head{Several copies of a quotient}
Let $A$ be simple. To add $r$ copies of $A$ to a module $B$, we take them together as one quotient $A^{\oplus r}$. Suppose
\[
 \Hom_\Gamma(B,A)=\Hom_\Gamma(B,A(\omega))=\Hom_\Gamma(A,B)=0.
\]
An extension $0\to B\to E\to A^{\oplus r}\to0$ is given by $r$ classes in $H^1(\Gamma,\Hom(A,B))$. By Corollary~\ref{cohom} their boundary values can be prescribed independently. If the $r$ columns of local classes, taken over all cusps, have rank $t$ over $\C$, the global classes can be chosen independent provided
\begin{equation}\label{columns}
 t+p(A,B)\ge r.
\end{equation}
Indeed, after changing basis in the quotient, lift $t$ independent columns and use independent elements of the kernel of restriction for the remaining columns.

No simple submodule of $E$ can then project nontrivially to the quotient, since that would split the extension on a copy of $A$. If $B$ has scalar endomorphisms, so does $E$. Every endomorphism preserves $B$, and after subtracting a scalar it kills $B$. It then factors through $A^{\oplus r}$, but $\Hom_\Gamma(A,E)=0$. We use the same argument at every step, choosing a fresh member of each family in Lemma~\ref{msimple} for every occurrence.

\subsection{The multiplicity spaces}
In one case we need a common summand in three different rows. We give its multiplicities explicitly since they determine the extra equations in Section~\ref{mlift}.

\begin{prop}\label{mmultiplicity}
At each cusp prescribe either column $\mathcal P$ or column $\mathcal Q$ of Table~\ref{mprofiles}, independently from cusp to cusp. There are modules $V_l$ realizing these partitions. The first row has a summand $A_7$ giving the distinguished part of size seven. Except when $X=D^2(2,3)$ with column $\mathcal P$, we have
\begin{equation}\label{mhom}
 \End_\Gamma V_l=\C I\quad(l\ge2),\qquad
 \Hom_\Gamma(V_l,V_m)=0\quad(l\ne m),\qquad
 p(V_l,V_{l+1})>0\quad(1\le l<14).
\end{equation}
For $\omega\ne1$ all $\Hom_\Gamma(V_l,V_m(\omega))$ vanish.

In the exceptional case write $V_l=H_l\oplus L^{\oplus n_l}$, where $n_2=n_6=1$, $n_8=2$ and the other $n_l$ are zero. The $H_l$ satisfy \eqref{mhom} in place of $V_l$. The four-dimensional module $L$ has scalar endomorphisms, cusp block $J_4$ and no maps to or from any $H_l$. Moreover
\[
 p(L,H_1)\ge1,\qquad p(L,H_j)\ge2\quad(j=3,5,7,9).
\]
\end{prop}

\begin{proof}
We distinguish three cases according to the base and, for the disk $D^2(2,3)$, the prescribed cusp partition. We set aside $A_7$ in row one. All other seven-dimensional factors are chosen distinct from it. We specify the modules from the bottom of each filtration, lifting local extensions by \eqref{columns}. At any cusp we may identify the previously constructed module with the local kernel by a separate choice of basis.

\head{Case 1. $X\ne D^2(2,3)$}
For the single-block factors in Lemma~\ref{msimple} the counts in its proof give
\[
 p_0(F_5,F_5)\ge0,\quad p_0(A_3,F_5)\ge2,\quad
 p_0(A_3,F_8)\ge3,\quad p_0(F_5,F_7),\ p_0(F_5,F_8)>0.
\]
Also $p_0(A_3,A_3)\ge-2$. For every row other than $1,2,8$ use $d_l/5$ distinct factors $F_5$. Lemma~\ref{mpartition} applies with $q=5$ to both partitions. The first extension is locally nonsplit because the larger block has length greater than five. In subsequent steps a block of length greater than five in the kernel $B$ makes $p_0(F_5,B)>0$, since the cusp fixed dimension $\sum_j\min(5,\nu_j)$ is then strictly less than $\dim B$. Thus a nonsplit lift always exists.

In row one set aside two trivial lines as well. Use factors $F_7,F_5,F_5$ in that order. The successive partitions are
\[
 (7)\longrightarrow(9,3)\longrightarrow(9,5,3),\qquad
 (7)\longrightarrow(10,2)\longrightarrow(11,6).
\]
The first step is nonsplit and the second admits a nonsplit lift by the positive contribution of $F_7$.

In row two take $F_8,A_3,F_5,A_3^{\oplus2}$. Before adding the last two copies the successive partitions are
\[
 (8)\longrightarrow(8,3)\longrightarrow(8,5,3),\qquad
 (8)\longrightarrow(11)\longrightarrow(11,5).
\]
For $\mathcal P_2$ extend the strings of lengths five and three by $J_3$ with parameter $x^2$ on each. This produces $(6,2)$ and $(4,2)$. For $\mathcal Q_2$ extend the two strings by $J_3$ with parameter one on each. The parabolic dimension for the last step is at least $3+2-2=3$.

In row eight take $F_5,F_5,F_5,A_3,F_5,A_3,F_5,A_3$. After the first factor the successive partitions are
\[
\begin{array}{c|lllllll}
 \mathcal P& (8,2)&(8,6,1)&(8,6,4)&(8,6,5,4)&(8,6,5,4,3)&(8,6,6,4,4,3)&\mathcal P_8\\
 \mathcal Q& (10)&(14,1)&(14,4)&(14,9)&(14,9,3)&(14,9,8)&\mathcal Q_8 .
\end{array}
\]
All single-block steps satisfy Lemma~\ref{mpartition}. For each $A_3$ the lower bound for $p_0$ is twice the number of preceding $F_5$ factors minus twice the number of preceding $A_3$ factors. Each $F_5$ after the first three has a positive contribution from $A_3$.

We explain why a repeated $A_3$ causes no obstruction in these two rows. Immediately after an occurrence of $A_3$ that will be repeated, write the quotient map as $B\to A_3$ with kernel $K$. The preceding vanishing $\Hom_\Gamma(K,A_3)=0$ makes this the only map up to scalars. The next quotient is a fresh $F_5$. We choose its extension with nonsplit pushout to $A_3$. Indeed,
\[
 \Pa(\Hom(F_5,B))\longrightarrow\Pa(\Hom(F_5,A_3))
\]
is onto. Lift a kernel representative in Lemma~\ref{linear} on the generators. Its error in the relation lies in $\Hom(F_5,K)$ and can be canceled there, since $\Hom_\Gamma(K,F_5(\omega))=0$. The target has dimension at least two, so adding a parabolic class achieves the required nonsplitting. A map from the new module to $A_3$ would either split this pushout or factor through $F_5$. Both are impossible for a nonzero map. This restores the vanishing before the next occurrence.

The only simple submodule of each constructed extension is its bottom factor. This factor occurs in no other row. The trivial lines occur only in row one. Hence a nonzero image between distinct rows is impossible, since it would contain a simple submodule of the target. The scalar assertion follows from \eqref{columns} and the argument following it. Twisted vanishing follows from the factors. For consecutive rows consisting of $F_5$ factors the cusp term is strictly improved by a block longer than five. For a pair involving row two or eight use the positive contribution of $A_3$ against $F_5$. In the first pair $F_7$ pairs positively with $F_8$ and all other contributions are nonnegative by \eqref{dimension}. This proves \eqref{mhom}.

\head{Case 2. $X=D^2(2,3)$ with column $\mathcal Q$}
There is just one cusp. For single-block factors we have $p_0(F_8,A)>0$ for $A=A_1,A_3,A_5,F_7,F_8$, with respective values $1,1,1,3,2$. The values of $p_0(F_7,A)$ for $A=A_3,A_5,F_7$ are $0,2,0$.

In row one set aside the two trivial lines and $A_7$. In the following table the middle column lists quotient dimensions from the top down, ending with the bottom factor. The last column gives the successive kernels starting from the prescribed partition. Use $A_j$ in dimensions $1,3,5$ and fresh $F_j$ in dimensions $7,8$.
\[
\begin{array}{c|l|l}
 l&\text{dimensions}&\text{kernel partitions}\\\hline
 1&1,8,8&(11,5),\ (8)\\
 2&7,7,8&(14,1),\ (8)\\
 3,5&3,7,7,8&(13,9),\ (13,2),\ (8)\\
 4&5,7,8&(14,1),\ (8)\\
 6&7,7,8,8&(14,8,1),\ (14,2),\ (8)\\
 8&5,7,7,7,8&(14,9,6),\ (14,8),\ (14,1),\ (8)\\
 9&3,7,7,8&(9,8,5),\ (9,6),\ (8)\\
 10&5,7,8&(13,2),\ (8)\\
 11&3,7,7,8&(11,7,4),\ (11,4),\ (8)\\
 12&5,7,8&(12,3),\ (8)\\
 13&3,7,7,8&(10,7,5),\ (10,5),\ (8)
\end{array}
\]
The interlacing inequalities hold throughout. The bottom $F_8$ supplies a positive parabolic dimension at each step, with all other contributions nonnegative. For row seven use five distinct $F_7$ and Lemma~\ref{mpartition} with $q=7$, as in Case~1. For row fourteen use the construction of $H_4$ in Case~3 below, since $\mathcal Q_{14}=\mathcal P_4$. The bottom factors in rows one to thirteen are distinct and never occur in another row. The same holds for the bottom factor in row fourteen. This gives the endomorphism and Hom assertions as in Case~1. In each adjacent pair the positive contribution from an $F_8$ persists. The only negative contribution possible is $-2$ from equal factors $A_3$ or $A_5$. Whenever this occurs, the pair $F_8,F_7$ already contributes $3$, and all remaining contributions are nonnegative.

\head{Case 3. $X=D^2(2,3)$ with column $\mathcal P$}
Use the nonsplit extension
\[
 0\longrightarrow A_1\longrightarrow L\longrightarrow A_3\longrightarrow0
\]
with local parameter one, which exists by Corollary~\ref{cohom}. It has a single block of length four, scalar endomorphisms and unique simple submodule $A_1$. Remove one copy of this block in each of rows two and six and two copies in row eight. We construct the remaining modules $H_l$.

In the following constructions put $D=F_7$, $U=F'_8$, $A=A_5$ and $S=A_3$. Always use fresh $D,U$, including in rows with the same partition. The counts above with cusp partition $(7,1)$ for $U$ give
\[
 p_0(D,U)=2,\quad p_0(A,D)=2,\quad
 p_0(A,U)=p_0(S,U)=p_0(S,D)=p_0(S,A)=0.
\]
We give the local extension columns explicitly. If $e_b$ generates a string of length $b$ in the kernel and $v$ lifts a generator of $J_q$, a column $f$ means $x^qv=f$ modulo $x^q$ times the kernel. A column $x^k e_b$ with $0\le k<\min(b,q)$ replaces $b$ by the two lengths $b+q-k,k$, omitting a zero. This follows from the invariant factors as in Section~\ref{module}.

\smallskip
\noindent\emph{Row one.}
In addition to $A_7$, start with $U$ and add $A$ using $x^4e_7$. This gives $(8,4,1)$. Add $S^{\oplus2}$ with columns $f=x^2e_8+xe_4$ and $xf$. They are independent modulo $x^3$ over $\C$. For the local block calculation subtract $x$ times the first lift from the second. The latter then splits off a $J_3$. On the other three generators of lengths $8,4,3$, the least orders of the entries, the two-rowed minors and the determinant of the relation matrix are $1,6,15$. Thus the lengths are $9,5,1$. The untouched $J_1$ gives the second part of size one.

\smallskip
\noindent\emph{Row two.}
Start with $D$ and add $A$ with zero local class, taking a nonsplit lift since $p_0(A,D)=2$. To $(7,5)$ add $S^{\oplus2}$ with independent columns $x^2 e_7,x^2 e_5$. The result is $(8,6,2,2)$.

\smallskip
\noindent\emph{Rows four, ten, twelve and fourteen.}
Start with $D$ and add $A^{\oplus2}$ with columns $x^4 e_7,0$. There are independent lifts by \eqref{columns}. To $(8,5,4)$ add $S$ with column $x^2e_5$, giving $(8,6,4,2)$.

\smallskip
\noindent\emph{Rows three, five, seven, nine, eleven and thirteen.}
Start with $U$ and add $D$ with zero local class and a nonsplit lift. The kernel $B$ now has partition $(7,7,1)$ and $p_0(A,B)\ge2$. In row seven add $A^{\oplus4}$ with columns
\[
 x^3 e_7,\quad x^4 e_7,\quad 0,\quad 0,
\]
using the same generator in both nonzero columns. They have rank two over $\C$ modulo $x^5$, so \eqref{columns} gives four independent global classes. Locally the second column can be cleared using $x$ times the first. The resulting partition is $(9,7,5,5,5,3,1)$. In the other five rows use just $A^{\oplus2}$ with columns $x^3e_7,0$, giving $(9,7,5,3,1)$.

\smallskip
\noindent\emph{Rows six and eight.}
Start with $U$ and add $D$ with column $x^6e_7$, giving $(8,6,1)$. Add $A$ with zero local class and a nonsplit lift, possible since $p_0(A,D)=2$. To $(8,6,5,1)$ add $S^{\oplus2}$ with independent columns $x^2e_5,e_1$, giving $(8,6,6,4,2)$.

\smallskip
All quotients in a given step have a simple type absent from the kernel. The argument following \eqref{columns} proves the scalar assertion and the vanishing between distinct $H_l$. No $H_l$ has a factor $A_1$, so no $H_l$ maps nontrivially to $L$. A map from $L$ to $H_l$ would factor through $S$, which is never a simple submodule.

For clarity, we give the remaining dimension check. Write $H'_1$ for $H_1$ without $A_7$. Record each module by $(d,u,v)$, its dimension and the two multiplicities of the eigenvalue one at orders two and three. The other two multiplicities at order three are equal. The data are
\[
\begin{array}{c|ccccccc}
 &H'_1&H_2&H_3&H_4&H_6&H_7&L\\\hline
 (d,u,v)&(19,9,5)&(18,8,6)&(25,13,7)&(20,10,6)&(26,12,8)&(35,19,9)&(4,2,2).
\end{array}
\]
Here $H_8$ has the data of $H_6$. The other repeated partitions have the same data as $H_3$ or $H_4$. For triples $(d,u,v),(d',u',v')$ with cusp partitions $\lambda,\mu$ we have
\[
 p_0=dd'-uu'-(d-u)(d'-u')-vv'-\tfrac12(d-v)(d'-v')
       -\sum_{i,j}\min(\lambda_i,\mu_j).
\]
Substitution gives
\[
\begin{array}{c|rrrr}
 p_0&H_2&H_4&H_6&L\\\hline
 H'_1&6&7&9&1\\
 H_3&13&12&17&2\\
 H_7&17&12&19&2
\end{array}
\]
which proves all the required inequalities.
\end{proof}

\section{Lifting the base action with prescribed boundary values}\label{mlift}

Let $S$ be an orientable Seifert piece with base as in Section~\ref{mbase}. Put $G=\pi_1(S)$, use \eqref{ses} and choose lifts $c_i$ of the boundary generators $\gamma_i$. Take $\ell$ as in \eqref{coordinate} and denote the actions in Proposition~\ref{mmultiplicity} by $D_l:\Gamma\to\GL(V_l)$. On $E$ in \eqref{mraw} define
\[
 D_0(g)(x^j\otimes v)=\omega(g)^j x^j\otimes D_l(g)v,\qquad
 D_0(g)T D_0(g)^{-1}=\omega(g)T .
\]

Let $L_r$ consist of the degree-$r$ endomorphisms commuting with $T$, with $\Gamma$ acting by conjugation via $D_0$. Put $L_+=\bigoplus_{r>0}L_r$ and $\mathcal U=I+L_+$. Since $L_rL_s\subset L_{r+s}$ and $L_r=0$ for $r>26$ by \eqref{mcentralpositions}, $\mathcal U$ is a unipotent group.

\begin{prop}\label{mprescribe}
For each $i$ choose a matrix $R_i$ commuting with $T$ such that $R_i-D_0(\gamma_i)$ raises degree by at least two. There is a representation $\rho:G\to\GL(E)$ with associated graded representation $D_0\circ\pi$ such that
\[
 \rho(z)=\exp T,\qquad \rho(c_i)=U_iR_iU_i^{-1}\quad\text{for some }U_i\in\mathcal U.
\]
\end{prop}

At a mixed torus we use $R_i=\exp(Y_0+Y_{\ge2})$ in a basis with $\exp Y_0=D_0(\gamma_i)$. The proposition lets us realize the higher terms as well as the prescribed partitions.

\begin{proof}

We solve the single matrix relation \eqref{baseword} as in Section~\ref{lifting}. Here the boundary corrections need not be central. Put
\[
 S_i=\exp(-\ell(c_i)T)R_i,\qquad
 C_i=\log(S_iD_0(\gamma_i)^{-1})\in\bigoplus_{r\ge2}L_r .
\]
For each free generator $g$ take $\exp(X_g)D_0(g)$, and for a cone generator take its conjugate form $\exp(X_g)D_0(g)\exp(-X_g)$. For $\gamma_i$ take $\exp(X_{\gamma_i}) S_i\exp(-X_{\gamma_i})$. Since $S_i=e^{C_i}D_0(\gamma_i)$, the last matrix equals
\[
 e^{X_{\gamma_i}}e^{C_i}e^{-\Ad(D_0(\gamma_i))X_{\gamma_i}}D_0(\gamma_i) .
\]
All $X_g$ belong to $L_+$. As before the cone orders are unchanged.

Moving the constants to the right leaves a product of exponentials. In the list of \eqref{word} insert the conjugate of $C_i$ by the preceding constant product immediately after the positive occurrence for $\gamma_i$. There is no final scalar correction. Let $E_r$ be degree $r$ in the logarithm of this product. Changing the degree-$r$ variables adds $\mathcal D_{L_r}X_r$ to $E_r$. On the position $J_l\to J_m$ of exponent $j$ in \eqref{mcentralpositions}, Lemma~\ref{linear} gives the test space $\Hom_\Gamma(V_m,V_l(\omega^{j+1}))$. We now solve the equations imposed by these tests. Outside the exceptional case of Proposition~\ref{mmultiplicity} put $H_l=V_l$. In the exceptional case keep the decomposition $V_l=H_l\oplus L^{\oplus n_l}$ of that proposition. The tests on the $H_l$ are the traces of the diagonal coefficients of $x^d$ at degree $2d$ for $l>d$ and $\omega^{d+1}=1$. The larger endomorphism algebra of $H_1$ gives no test since $x$ kills $J_1$. There are no tests between $H_l$ and $L$.

In the exceptional case $\omega=1$. Between the copies of $L$ in rows $i,j\in\{2,6,8\}$ the tests are all entries of an $n_j\times n_i$ matrix, obtained by tracing each block over $L$. By \eqref{mcentralpositions} they occur exactly once in each positive even degree $r$ satisfying
\begin{equation}\label{intervaltests}
 |i-j|\le r\le i+j-2.
\end{equation}
In particular there are no tests in odd degree. At each even degree we solve the tests between distinct rows containing $L$, then those within each such row, and finally the scalar tests on the $H_l$.

\head{Changes in a tested degree}
For a homogeneous term of degree $s$ from row $i$ to row $j$ the string part sends $1$ to $x^{(s-i+j)/2}$. We specify its coefficient by a kernel representative of Lemma~\ref{linear}. A correction of degree $r-1$ of this kind preserves all equations through degree $r-1$. For $r>2$ its effect in degree $r$ comes only from its quadratic products with the degree-one terms. In particular, any product involving the correction and some $C_i$ has degree at least $r+1$. For $r=2$ we choose the degree-one terms together, using the full quadratic expression.

The calculation in Section~\ref{lifting} applies to each pair of composable blocks. The contribution to a trace test is the pairing of Lemma~\ref{pair}, up to the sign given by the order of the two blocks. In a path $i\to h\to j$ of degrees $s,r-s$, the exponents add to $(r-i+j)/2$. Hence the composite is nonzero whenever the individual maps are allowed and \eqref{intervaltests} holds. The coefficient of the composite is then the indicated pairing. For opposite arrows between two rows the contributions to their diagonal traces have opposite signs when both tests exist. For repeated copies the same rule applies entry by entry.

\head{The additional tests on $L$}
This part is needed only over $D^2(2,3)$ with column $\mathcal P$. An arrow $i\to h$ in the following table goes from the copies of $L$ in row $i$ to $H_h$. Its reverse goes from $H_h$ to those copies. For adjacent rows the two directions have dual spaces of parabolic classes by Lemma~\ref{pair}. We choose the following degree-one classes, fixing representatives throughout.
\[
\begin{array}{c|l}
 \text{rows}&\text{classes fixed in degree one}\\\hline
 2,3&\text{one nonzero class in each direction}\\
 6,7&\text{one nonzero class in each direction}\\
 2,1&\text{one nonzero class from row two to row one}\\
 6,5&\text{one nonzero class from row six to row five}\\
 8,9&\text{two independent classes from row eight to row nine}
\end{array}
\]
The dimensions in Proposition~\ref{mmultiplicity} suffice. For $r=2$ take the remaining arrows involving $L$ initially zero. For $r>2$ the degree-one choices already made, including the reverse arrows chosen below, remain fixed.

First solve the tests between row two and rows $j=6,8$ whenever \eqref{intervaltests} holds. For $2\to j$ use a correction $H_3\to L^{\oplus n_j}$ in row $j$ of degree $r-1$, paired with the fixed arrow $2\to3$. For $j\to2$ use the reverse correction and the fixed arrow $3\to2$. The degree is allowed since $j-3\le r-1\le j-1$. Both maps onto the test entries are surjective by perfectness. Row three has no other neighbor containing $L$.

Next solve $6\to8$ and $8\to6$ through $H_7$. Pair the fixed arrows between rows six and seven with the two variable directions between $H_7$ and the copies of $L$ in row eight, in degree $r-1$. Here $1\le r-1\le11$, so both directions are allowed. Each test has two entries, independently adjustable by the two copies. These changes can affect the diagonal in row eight but no other test on $L$ already solved. At $r=2$ the product of two variable arrows through $H_7$ contributes only to diagonal blocks.

Finally solve the diagonal tests of the copies of $L$ in rows $2,6,8$ through $H_1,H_5,H_9$, respectively. Use the reverse arrows of degree $r-1$ paired with the last three choices in the table. For $r=2d$ the two maps on strings compose to $x^d$ whenever $d<i$ on the tested row $i$. Each intermediate row is adjacent to just one row containing $L$. For instance, let $v_1,v_2\in\Pa(\Hom(L,H_9))$ be the two independent classes from row eight to row nine. If $D=(D_{ab})$ is the current matrix of tests on row eight, the two reverse classes $w_a\in\Pa(\Hom(H_9,L))$ must satisfy
\[
 D+\begin{pmatrix}
 B(w_1,v_1)&B(w_1,v_2)\\
 B(w_2,v_1)&B(w_2,v_2)
 \end{pmatrix}=0 .
\]
The map $w\mapsto(B(w,v_1),B(w,v_2))$ is onto $\C^2$ by perfectness and independence. We can therefore prescribe the two rows separately. This completes the tests on $L$ and may change the traces on the $H_l$.

\head{The diagonal tests on the $H_l$}
For $2\le l\le14$ let $P_l:J_{l-1}\to J_l$ be multiplication by $x$ and let $Q_l:J_l\to J_{l-1}$ be reduction. In degree one fix an upward term $P_l\otimes u_l$ on these summands, where $u_l$ represents a nonzero class of $\Pa(\Hom(H_{l-1},H_l)(\omega))$. Such a class exists by Lemma~\ref{pair} and Proposition~\ref{mmultiplicity}. These terms and all changes below involve only $H$ summands, so they cannot enter a quadratic path with both ends on $L$.

At a tested degree $r=2d$ we have $\omega^{d-1}=1$. Add to the degree-$(r-1)$ tuple
\[
 \Delta=\sum_{l>d} x^{d-1}Q_l\otimes w_l,\qquad
 w_l\in\Pa(\Hom(H_l,H_{l-1})),
\]
using kernel representatives. The two compositions with $P_l$ give $x^d$ on rows $l$ and $l-1$, with zero on the latter for $l=d+1$. Two downward terms never contribute to a diagonal, including at $r=2$. Writing $s_l=B(u_l,w_l)$ with the sign for the contribution on row $l$, the changes are $s_l-s_{l+1}$, with $s_{15}=0$. Thus for current traces $e_l$ we prescribe
\[
 s_l=-\sum_{j=l}^{14} e_j \qquad (d+1\le l\le14).
\]
Perfectness allows these choices independently.

With all tests zero, solve the linear equation in degree $r$. Degrees without tests require only the linear equation. This procedure ends in degree $26$ and gives an action $F$ of $\Gamma$. Finally $\rho(h)=\exp(\ell(h)T)F(\pi h)$ is multiplicative by \eqref{coordinate} and $F(g)TF(g)^{-1}=\omega(g)T$. Its associated graded action is $D_0\circ\pi$. For $U_i=\exp(X_{\gamma_i})$ we obtain $\rho(c_i)=e^{\ell(c_i)T}U_i S_i U_i^{-1}=U_i R_i U_i^{-1}$ since $U_i$ commutes with $T$.
\end{proof}

\section{Gluing and faithfulness}\label{mglue}

Call the hyperbolic vertices and the Seifert vertices with negative base orbifold Euler characteristic principal. We allow terminal copies of $K$ as in Section~\ref{gluing}. Assume that adjacent principal Seifert fibers have distinct slopes and that the fiber from a principal Seifert piece incident to $K$ is not fixed by $\mu$. These conditions are checked in Section~\ref{mcover}. We allow loops in the graph of pieces. At each principal vertex $v$ write $G_v$ for the piece group and $P_e<G_v$ for the subgroup of the boundary torus at incidence $e$. A loop has two distinct incidences. For a terminal edge retain just the principal incidence $e$ and put $\bar e=e$.

\subsection{The length-seven block at a mixed torus}\label{blockchoice}
Fix a mixed torus with Seifert fiber $z_v$ and complementary generator $c_i$ as in Section~\ref{mlift}. Before matching the boundary actions we specify which block on the hyperbolic side will correspond to $A_7$ on the Seifert side. We also construct a fixed vector and a fixed linear form on the full torus module whose images on that block are both nonzero.

For the fiber logarithm $T$ define
\[
 K_T=\ker T/(\ker T\cap\operatorname{im}T).
\]
In \eqref{mraw} each block of length greater than one has its kernel in its image, so $K_T$ identifies with $V_1$. A torus-fixed vector determines a class in $K_T$, and a torus-fixed linear form restricts to a functional on $K_T$ since it kills $\operatorname{im}T$.

\head{The fiber quotient}
Put $U=C$ and let $X,Y$ denote the two logarithms on $U$. By Lemma~\ref{morthogonal}, $C\otimes C$ identifies with $\End(U)$ under conjugation. The skew operators $\mathfrak o(U)$ form a direct summand, with complementary summand the self-adjoint operators. Both logarithms are skew. We work on $\mathfrak o(U)$, where $T=\operatorname{ad}X$, and write $K_T^-$ for its contribution to $K_T$.

The operator $X$ has five blocks of length seven and one of length one. Put $W=\operatorname{im}X^6$. Since $X^6$ identifies $U/\ker X^6$ with $W$, the pair $(7,5)$ shows that $D=Y|_W$ is regular nilpotent. The self-adjointness of $X^6$ gives a nondegenerate symmetric form
\[
 (X^6v,X^6w)_W=\langle v,X^6w\rangle.
\]
On the full centralizer of $X$, restriction to $W$ is onto $\End(W)$, since one can act by a given matrix at every level of the five long blocks and by zero on the short block. Restriction respects adjoints by the displayed formula, so taking skew parts gives a surjection onto $\mathfrak o(W)$. If $R=[X,S]$ commutes with $X$, then $0=[X^7,S]=7X^6R$, so $R$ kills $W$. Restriction therefore induces a surjection $K_T^-\to\mathfrak o(W)$.

For the dimension count, identify the long blocks with $\Sym^6(\C^2)\otimes\C^5$ for the raising operator $X$. Only the trivial summands for this $\mathfrak{sl}_2$ contribute to $K_T^-$. The unique invariant line in $\Sym^6\otimes\Sym^6$ is symmetric. Hence the exterior square of the long blocks contributes $\bigwedge^2\C^5$, and the terms involving the short block contribute nothing. Thus both spaces have dimension ten, and $K_T^-\cong\mathfrak o(W)$ with complementary logarithm $\operatorname{ad}D$.

\head{A fixed vector and a fixed form}
On $\mathfrak o(U)$ take
\[
 a=Y^3,\qquad f(R)=\tr_U(Y^3R),
\]
extending by zero on the self-adjoint summand and on $C\otimes B$. The odd power $Y^3$ is skew and commutes with both logarithms, so $a$ and $f$ are fixed. Every invariant linear form kills $a$. Indeed, by nondegeneracy of trace its restriction to $\mathfrak o(U)$ pairs against a skew operator commuting with $Y$. The product of that operator with $Y^3$ is nilpotent.

On $K_T^-\cong\mathfrak o(W)$ the induced vector and form are
\[
 \bar a=D^3,\qquad \bar f(R|_W)=7\tr_W(D^3R|_W)\qquad([X,R]=0).
\]
To compute the trace, use the filtration by the images of the powers of $X$. Indeed, $X^{6-j}$ identifies $X^jU/X^{j+1}U$ with $W$ for $1\le j\le6$. These identifications intertwine both $Y$ and $R$ with their restrictions. For $j=0$ the surjection $U/XU\to W$ has one extra kernel line. Both operators preserve this line and $Y$ acts there by zero. Thus each of the seven layers contributes the same trace.

\head{Choosing the block}
Identify $W$ with $\Sym^4(\C^2)$ so that $D$ is the raising operator. We can make this identification isometric for the invariant form. The comparison operator of the two forms commutes with the single block $D$, hence is a polynomial in $D$ with nonzero constant term. Its truncated binomial series gives a self-adjoint square root commuting with $D$, hence the required isometry. In
\[
 \mathfrak o(W)\cong\bigwedge^2 W\cong
 \Sym^6\oplus\Sym^2
\]
the vector $D^3$ has weight six and is killed by $\operatorname{ad}D$. It therefore spans the highest weight line of $\Sym^6$. The invariant trace pairing is nondegenerate on each summand since they are pairwise inequivalent and self-dual. Thus the induced form is nonzero on the length-seven block and vanishes on the other summand. Extend this splitting of $K_T^-$ by any Jordan decomposition on its invariant complement in $K_T$. We may identify the length-seven block with $A_7$ before applying Proposition~\ref{mprescribe}. An intertwiner on each multiplicity space extends as $I_{J_l}$ tensored with that intertwiner and preserves degrees. The later conjugation by $U_i$ acts trivially on $K_T$ because $U_i-I$ raises degree and the quotient is concentrated in degree zero.

\subsection{Matching the torus representations}\label{matchactions}
If all principal vertices are hyperbolic, we may use $E_v=\bigwedge^2 E_3$ of dimension $n=120$ at every principal vertex. For the general mixed case use $E_v=(C\otimes C)\oplus(C\otimes B)$ of dimension $n=N=2\,592$ at every hyperbolic vertex. In both cases Proposition~\ref{mjetprop} identifies the torus actions between hyperbolic pieces by functoriality.

At a principal Seifert vertex choose a fiber $z_v$ and lifts $c_i$ of the boundary generators as in Section~\ref{mlift}. We specify the partitions in Proposition~\ref{mmultiplicity} and the matrices $R_i$ in Proposition~\ref{mprescribe}.

\head{Mixed tori}
Transport $(z_v,c_i)$ to the hyperbolic side and use $\mathcal P_l$. By \eqref{mmixed} a change of basis on the multiplicity spaces gives $\exp Y_0=D_0(\gamma_i)$ and preserves $T$. On $V_1$ match the length-seven block specified in Section~\ref{blockchoice} with $A_7$. Take $R_i=\exp(Y_0+Y_{\ge2})$ in this basis. Thus $R_i-D_0(\gamma_i)$ raises degree by at least two.

\head{Two principal Seifert sides}
Use $\mathcal Q_l$. Write the opposite fiber as $z'=c_i^p z_v^q$ with $p\ne0$ and take $R_i=\exp(-qT/p)D_0(\gamma_i)$. The two fiber logarithms are then $T$ and $p\log D_0(\gamma_i)$. Since nonzero scaling preserves nilpotent block sizes, this is the module \eqref{mrectangle} on both sides, with variables exchanged. The fibers generate a subgroup of index $|p|$, so the identification extends to the torus by uniqueness of unipotent roots, $B^{1/|p|}=\exp(|p|^{-1}\log B)$.

\head{A Seifert piece adjoining $K$}
Use $\mathcal Q_l$ with $z'=\mu(z_v)$ and the same rule for $R_i$. This time the two markings are exchanged by $\mu$ itself. In \eqref{mrectangle} choose a bijection between the copies indexed by $(l,m)$ and $(m,l)$, using inverse bijections in the opposite order and the identity on the index set when $l=m$. Exchanging the variables gives an involution. Choose the rectangle for $J_1\otimes A_7$ as one of the copies indexed by $(1,7)$. Its partner has index $(7,1)$.

On unglued Seifert tori take $\mathcal P_l$ and $R_i=D_0(\gamma_i)$. Proposition~\ref{mprescribe} realizes all these choices up to conjugations by $U_i$ commuting with $T$. We thus have representations $\rho_v:G_v\to\GL(E_v)$ of common dimension $n$ and, for each ordinary oriented edge $e$ from $v$ to $w$, an invertible intertwiner $Z_e:E_w\to E_v$ of the torus actions with $Z_{\bar e}=Z_e^{-1}$.

At a terminal Seifert incidence let $Z_e$ be the involution just constructed, transported to the actual representation by the same change of basis as the torus action. At a terminal hyperbolic incidence Proposition~\ref{mjetprop} gives an involution $J_U$ on each module $U=E_m$ used at the vertex. In dimension $120$ take $Z_e=\Ad(J_{E_3})$ on $\mathfrak o(E_3)$. In dimension $2\,592$ use the two involutions $J_C,J_B$. On
\[
 E_v=\End(C)\oplus(C\otimes B)
 \quad\text{take}\quad
 Z_e=\Ad(J_C)\oplus(J_C\otimes J_B).
\]
Conjugation by $J_U$ preserves the skew operators since $J_U$ preserves the symmetric form up to sign. Thus at every terminal incidence $Z_e^2=I$ and $Z_e$ implements $\mu$.

\subsection{Fixed vectors and linear forms at a torus}
We need matrix coefficients that detect when two lifts of boundary components coincide.

\begin{lem}\label{mtest}
At each principal vertex $v$ there are $P_e$-fixed vectors $a_e\in E_v$ and linear forms $f_e\in E_v^*$ fixed by $P_e$ such that
\begin{equation}\label{mdetector}
 f_e(\rho_v(g)a_d)=0\quad\Longleftrightarrow\quad e=d\ \text{and}\ g\in P_e
\end{equation}
for all incidences $e,d$ and $g\in G_v$. Every $P_e$-fixed linear form kills $a_e$. At a terminal incidence the choices can be made so that $Z_e a_e=a_e$ and $f_e Z_e=-f_e$. Each principal vertex action $\rho_v$ is faithful, and $\rho_v(g)$ is unipotent exactly when $g$ is conjugate into a boundary group.
\end{lem}

\begin{proof}
For a fixed $g$ choose either lift $J\in\SL_2(\C)$ of its holonomy at a hyperbolic vertex, or take a real lift of absolute determinant one of the holonomy of $\pi(g)$ at a Seifert vertex. Choose $w_e\ne0$ on the corresponding cusp line in $\C^2$. Then
\[
 \det(w_e,Jw_d)=0\quad\Longleftrightarrow\quad e=d\ \text{and}\ g\in P_e,
\]
since distinct cusps have disjoint orbits of fixed points and the stabilizer of each point is its cusp group. For a Seifert piece the preimage of that group is $P_e$.

\head{Hyperbolic vertices}
Write $\eta$ for the action on $U=E_3$ or $C$, with $r=2$ or $4$, respectively. By Lemma~\ref{morthogonal}, $\bigwedge^2 U$ identifies with $\mathfrak o(U)$ under conjugation by $\eta$. Choose two primitive elements $z_e^+,z_e^-$ in the torus lattice. At a terminal incidence use $a^2,b$ of \eqref{Klein}, respectively. At an ordinary incidence the two can be the same. Put
\[
 a_e=\log\eta(z_e^+),\qquad f_e(R)=\tr\big(\log\eta(z_e^-)R\big)\quad(R\in\mathfrak o(U)),
\]
extending the form by zero on the complementary summands. The logarithms are skew since adjoint takes the torus matrices to their inverses. Both $a_e$ and $f_e$ are torus-fixed. At a terminal incidence $\mu$ fixes $a^2$ and inverts $b$, giving the two asserted signs by invariance of trace. By nondegeneracy of trace on $\mathfrak o(U)$, any invariant form there pairs against a skew operator commuting with the torus. Its product with $a_e$ is nilpotent, so the form kills $a_e$.

Write $N_e^\pm(v)=b_e^\pm\det(w_e,v)w_e$, $b_e^\pm\ne0$, for the logarithms of the unipotent lifts of the holonomies of $z_e^\pm$.

The trace form of $\Sym^r$ on $\mathfrak{sl}_2$ is $\binom{r+2}{3}$ times the standard trace form, by invariance and summing the squares of the weights $r,r-2,\ldots,-r$. Computing the trace on the $r+3$ copies of $\Sym^r$ and the trivial line in Section~\ref{mjets} gives
\begin{equation}\label{mtracecalc}
 f_e(\rho_v(g)a_d)=(r+3)\binom{r+2}{3}\tr(N_e^- JN_d^+J^{-1})
 =-(r+3)\binom{r+2}{3}b_e^- b_d^+\det(w_e,Jw_d)^2 .
\end{equation}

\head{Seifert vertices}
The quotient $K_T=V_1$ of Section~\ref{blockchoice} is common to all incidences at this vertex. The action on it is $D_1\circ\pi$, since $\mathcal U$ acts trivially there. For a torus-fixed vector $a_d$ and a torus-fixed form $f_e$ we therefore have
\[
 f_e(\rho_v(g)a_d)=\bar f_e\bigl(D_1(\pi(g))\bar a_d\bigr),
\]
where bars denote the induced vector and form on $K_T$. This holds even for $e\ne d$ because $T$ is the same fiber logarithm at both tori.

We seek lifts of the fixed vector and form on $A_7\subset V_1$. At any torus with no hyperbolic side, $J_1\otimes A_7$ is a direct summand for the prescribed action. The fiber acts trivially and the complementary logarithm has one block $J_7$. Take its last vector and the functional extracting the first coordinate, extended by zero. Every invariant form kills the last vector since it lies in the image of the logarithm.

At a mixed torus use the vector and form of Section~\ref{blockchoice} in the basis chosen in Section~\ref{matchactions}. In either case, if $a,f$ are the pair for the prescribed action, take
\[
 a_e=U_i a,\qquad f_e=f\circ U_i^{-1}.
\]
This gives the required fixedness and vanishing for the actual action. Since $U_i$ induces the identity on $K_T$, the induced pair is unchanged.

At a terminal Seifert incidence replace this pair by
\[
 a_e+Z_e a_e,\qquad f_e-f_e Z_e .
\]
The added vector and form are supported, before the prescribed change of basis, on the partner rectangle $(7,1)$. The vector lies in $\ker T\cap\operatorname{im}T$, and the form vanishes on $\ker T$ since it extracts the constant term on a length-seven fiber block. These assertions persist under conjugation by $U_i$ since it commutes with $T$. Thus the induced pair on $K_T$ is unchanged. The new pair has the required signs. Every invariant form also kills $Z_e a_e$ since $Z_e$ normalizes the peripheral action.

At every principal Seifert incidence the induced vector in $A_7$ and the restricted form are nonzero multiples of $w_e^6$ and $v^6\mapsto\det(w_e,v)^6$, respectively. Consequently
\[
 f_e(\rho_v(g)a_d)=b_e c_d\det(w_e,Jw_d)^6
\]
for nonzero constants $b_e,c_d$. This proves \eqref{mdetector} at Seifert vertices.

\head{Faithfulness and unipotence}
At each principal vertex $\rho_v$ contains a positive even symmetric power of the holonomy as a subquotient. At a Seifert vertex use $A_7$, and at a hyperbolic vertex take the product of a $\Sym^r$ layer and the trivial layer in the associated graded of $\bigwedge^2 U$. Trivial action forces projectively trivial holonomy by considering pure powers. At a Seifert vertex this leaves only $g=z_v^j$, and $\exp(jT)=I$ forces $j=0$. Unipotence forces both eigenvalues of $J$ to agree by consecutive weights. The holonomy is then trivial or parabolic, hence conjugate into a cusp group. The converse holds by construction.
\end{proof}

\subsection{Reduced words}

\begin{thm}\label{mixedtree}
For the splitting in Section~\ref{matchactions} with ordinary edges of length one and terminal edges of length $1/2$, let $\mathfrak T$ denote its Bass--Serre tree. For any principal base vertex $o$ the vertex representations extend, up to transport, to a representation over $k[u]$ satisfying \eqref{distance} in the same complex dimension $n$, where $k\subset\C$ is countable. Specialization at a complex number transcendental over $k$ is faithful and detects conjugacy into cutting and boundary tori by unipotence.
\end{thm}
\begin{proof}

Following Wise \cite[Section~4]{Wise} and Wu and Ye \cite[Theorem~2.3]{WY}, use independent indeterminates $\alpha_e,\beta_e$ for each ordinary oriented edge and put
\[
 x_e=\alpha_e a_e+\alpha_{\bar e} Z_e a_{\bar e},\qquad
 \psi_e=\beta_e f_e-\beta_{\bar e} f_{\bar e} Z_e^{-1}.
\]
Both are torus-fixed, with $Z_ex_{\bar e}=x_e$ and $\psi_e Z_e=-\psi_{\bar e}$. By Lemma~\ref{mtest} and transport, $\psi_e$ kills both terms of $x_e$. Even on a loop, $e$ and $\bar e$ are distinct incidences with independent variables. At a terminal incidence put $x_e=a_e$, $\psi_e=f_e$. The same transport identities hold by Lemma~\ref{mtest}. At a turn from $d$ to $e$ the coefficient of $\beta_e\alpha_d$ in $\psi_e\rho_v(g)x_d$ is $f_e(\rho_v(g)a_d)$, omitting a variable for each terminal incidence. When both are terminal the entire expression is this scalar.

For a further indeterminate $u$ set
\[
 X_e=(I+u x_e\psi_e)Z_e=Z_e-u x_e\psi_{\bar e}.
\]
The first factor commutes with the torus action. Since $(x_e\psi_e)^2=0$ and $Z_ex_{\bar e}\psi_{\bar e}Z_e^{-1}=-x_e\psi_e$, we have $X_{\bar e}=Z_e^{-1}(I-u x_e\psi_e)=X_e^{-1}$. Use $X_e$ for ordinary transport. At a terminal incidence it is an involution implementing $\mu$. Use identity edge transport and assign to $a$ the matrix $\exp(\frac12\log\rho_v(a^2))X_e$. As in Section~\ref{gluing}, this satisfies the Klein bottle relations. The extra factor fixes $x_e$, so the coefficient of $u$ remains $-x_e\psi_{\bar e}$. The path presentation \cite[Chapter~I, Section~5]{Serre} gives a representation on based loops.

The constant matrix and vector entries generate a countable field since the graph is finite and the groups are finitely generated. Choose the $\alpha_e,\beta_e$ algebraically independent over that field and adjoin them to get $k$. In particular $x_e$ and $\psi_e$ are nonzero. Apply Lemma~\ref{normtest} with the set $k^\times x_e$ at incidence $e$. Indeed the coefficient $-x_e\psi_{\bar e}$ has image $k x_e$, and the coefficient of $\beta_e\alpha_d$ computed above is nonzero at every reduced turn by \eqref{mdetector}. This gives \eqref{distance}. Consequently unipotent images can occur only for elements fixing a vertex. Lemma~\ref{mtest} handles principal vertices. At a terminal vertex $P$ acts faithfully and unipotently. Each element outside $P$ acts by $-1$ on the line spanned by the nonzero $\log\rho_v(b)$ under conjugation, excluding unipotence. Thus faithfulness and the unipotence criterion hold and persist under specialization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mallhyper}]
The closed hyperbolic case was settled in Section~\ref{mjets}. In all other cases we have just constructed a representation of complex dimension $120$.
Restriction of scalars preserves faithfulness and unipotence in both directions, giving real dimension $2\cdot120=240$.
\end{proof}

\section{Proof of Theorem~\ref{mixed}}\label{mcover}

\begin{proof}
Every Seifert piece in a mixed manifold has nonempty incompressible boundary. If its base has nonnegative orbifold Euler characteristic then the piece is a solid torus, $T^2\times I$ or $K$ \cite[Proposition~10.3.33 and Corollary~10.3.34]{Martelli}. Incompressibility excludes a solid torus and JSJ minimality excludes a product. A copy of $K$ has a single boundary torus. Two such pieces cannot meet since their union would be a whole component without a hyperbolic piece. Thus each copy is terminal.

Minimality gives distinct fiber slopes between adjacent principal Seifert pieces. At a terminal torus on a principal Seifert piece the fiber slope cannot be fixed by $\mu$, since both fixed slopes extend across $K$ as fibers by Section~\ref{reduction}. There is no slope condition on a hyperbolic piece adjoining $K$. The cusp involution of Proposition~\ref{mjetprop} applies there directly.

Theorem~\ref{mixedtree} now gives the required action in complex dimension $2\,592$. Restricting scalars preserves faithfulness and the unipotence criterion, giving real dimension $5\,184$.
\end{proof}

\begin{rem}
If every Seifert piece of a mixed manifold is a twisted interval bundle over the Klein bottle, the bound improves to $240$. Indeed, all principal vertices are then hyperbolic. Use $\bigwedge^2 E_3$ at each of them and the involutions of Section~\ref{matchactions} at the terminal tori. Theorem~\ref{mixedtree} applies in complex dimension $120$.
\end{rem}

\medskip
\noindent\textbf{Acknowledgment.}
ChatGPT was used to develop and check mathematical arguments, to assist with symbolic calculations and to draft and revise the manuscript.


\begin{thebibliography}{99}
\bibitem{AFW}
M. Aschenbrenner, S. Friedl and H. Wilton,
\emph{$3$-Manifold Groups},
EMS Series of Lectures in Mathematics, European Mathematical Society, 2015.

\bibitem{K3}
R. \.I. Baykur, R. C. Kirby and D. Ruberman (eds.),
\emph{K3: A New Problem List in Low-Dimensional Topology},
Mathematical Surveys and Monographs \textbf{295}, American Mathematical Society, 2026.

\bibitem{Button}
J. O. Button, A $3$-manifold group which is not four dimensional linear,
\emph{J. Pure Appl. Algebra} \textbf{218} (2014), 1604--1619.

\bibitem{Guo}
Q. Guo, A uniform bound for the real linear dimension of Seifert manifold groups, \href{https://arxiv.org/abs/2612.33821}{arXiv:2612.33821}, 2026.

\bibitem{Kirby}
R. Kirby, Problems in low-dimensional topology, in \emph{Geometric Topology, Part 2} (W. H. Kazez, ed.), AMS/IP Studies in Advanced Mathematics \textbf{2.2}, American Mathematical Society and International Press, 1997, 35--473.

\bibitem{Uniform}
\emph{\href{https://hexagonmath.org/2612.04159v1}{Uniform linearity of graph manifold groups}},
Hexagon preprint 2612.04159v1, 2026. Contributed by Wenbiao Liu.

\bibitem{Martelli}
B. Martelli, \emph{\href{https://people.dm.unipi.it/martelli/Geometric_topology.pdf}{An Introduction to Geometric Topology}}, version 4, September 2025.

\bibitem{MFP}
P. Menal-Ferrer and J. Porti, Local coordinates for $\SL(n,\C)$-character varieties of finite-volume hyperbolic $3$-manifolds, \emph{Ann. Math. Blaise Pascal} \textbf{19} (2012), 107--122.

\bibitem{MFPtw}
P. Menal-Ferrer and J. Porti, Twisted cohomology for hyperbolic three manifolds, \emph{Osaka J. Math.} \textbf{49} (2012), 741--769. See also \href{https://arxiv.org/abs/1001.2242v2}{arXiv:1001.2242v2}.

\bibitem{PW}
P. Przytycki and D. T. Wise, Mixed $3$-manifolds are virtually special,
\emph{J. Amer. Math. Soc.} \textbf{31} (2018), 319--347.

\bibitem{Scott}
P. Scott, The geometries of $3$-manifolds,
\emph{Bull. London Math. Soc.} \textbf{15} (1983), 401--487.

\bibitem{Serre}
J.-P. Serre, \emph{Trees}, Springer-Verlag, 1980.

\bibitem{Weil}
A. Weil, Remarks on the cohomology of groups,
\emph{Ann. of Math.} (2) \textbf{80} (1964), 149--157.

\bibitem{Wise}
D. T. Wise, Linearity of graph-manifold groups,
\href{https://arxiv.org/abs/2610.13801}{arXiv:2610.13801}, 2026.

\bibitem{WY}
X. Wu and S. Ye, $3$-manifold groups are linear,
\href{https://arxiv.org/abs/2610.17608}{arXiv:2610.17608}, 2026.

\end{thebibliography}
\end{document}